\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Zheyu Zhou},pdflang={en},
 pdftitle={Exact Guarantees for Online Maximin Shares with Binary Types}}

\AddToHook{env/table/begin}{\setlength{\tabcolsep}{4pt}}

\newcommand{\score}{\operatorname{sc}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{Exact Guarantees for Online Maximin Shares\\with Binary Types}
\author{Zheyu Zhou\\
Department of Mechanical \& Industrial Engineering, University of Toronto}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study online fair division of indivisible goods among $n$ agents with $k$ possible binary types.
Each type values a bundle by the number of goods it approves. The allocator knows the goods,
$n$, and all types in advance. Agents reveal their types upon arrival and immediately receive
irrevocable bundles. Types may repeat.

Previous work determines the exact maximin share (MMS) guarantee for two agents and for certain
families of designs. We determine the optimal deterministic guarantee for every $k,n\ge2$.
Let $V$ be the largest number of points whose pairs can be covered by $k-1$ sets of size at most $n$.
The optimal fraction of MMS is $1/\lfloor V/n\rfloor$. We prove that the upper bound imposed by
the first allocation remains tight throughout the arrival sequence.

For fixed $k$, the optimal guarantee is eventually periodic in $n$ and need not converge.
Given $\lfloor V/n\rfloor$, our policy runs in polynomial time. A single polynomial-time policy
attains the worst-case guarantee over all $n$ without computing covering numbers.
For a given instance, approximating the optimal guarantee within a factor $k^{1/2-\varepsilon}$
is NP-hard for every fixed $0<\varepsilon<1/2$, even for two agents.
\end{abstract}
\section{Introduction}\label{sec:intro}

We study the online allocation of a finite set of indivisible goods to $n$ agents.
Each agent has one of $k$ possible \emph{binary types}. A type approves a set of goods
and values a bundle by the number of approved goods it contains. The allocator knows
the goods, $n$, and all $k$ types in advance. Each agent reveals their type upon arrival
and must immediately receive an irrevocable bundle of the remaining goods. Types may
repeat or never appear.

An agent's \emph{maximin share} (MMS) is the largest minimum value they can obtain
by partitioning the original goods into $n$ bundles \citep{budish}. For an agent who
approves $w$ goods, this is $\lfloor w/n\rfloor$. What fraction of their MMS can
deterministic policies guarantee to every agent on every arrival sequence, whatever the instance is?

\citet{kms} introduce the model with known types. For additive valuations,
\citet{zhou} determines the optimal leading constant as $k$ grows. For binary types,
the same work gives the exact guarantee for two agents and for certain families of
designs. The upper bound comes from a restriction on the first allocation.
We prove that a deterministic policy can match this bound for every $k$ and $n$.

\paragraph{How the first arrival gives an upper bound.}
The pair obstruction goes back to \citet[Section~4.2]{kms}.
\citet[Section~4]{zhou} uses it with pair covers on a multiple of $n$ points.
Suppose one type approves all the goods and each of the other $k-1$ types approves
exactly $n$ goods. Suppose further that every pair of goods is approved by at least
one of these $k-1$ types. If the first agent has the all-goods type and receives two
or more goods, the remaining $n-1$ agents may all have a type that approves two of
them. At most $n-2$ of their approved goods remain. At least one agent then receives
value zero, although their MMS is one. Thus any positive guarantee limits the first
agent to one good.

\paragraph{Can later arrivals force a smaller guarantee?}
There are instances in which every possible first agent can receive their full MMS
while leaving enough for any continuation in which all later agents have the same type.
Yet no online policy guarantees full MMS on every sequence for these instances (Appendix~\ref{sec:six}).
How can the first allocation alone give the exact worst-case guarantee?
We show that if our policy ever fails at a later arrival, we can turn that failure
into a first-arrival obstruction for the original number of agents.

\subsection{Results}\label{sec:results}

Let $\alpha_{k,n}$ be the largest fraction of MMS such that every instance
with $k$ binary types and $n$ agents admits a deterministic policy guaranteeing
that fraction to every agent on every sequence. Randomized policies have the same optimum if the guarantee must
hold with probability one (Section~\ref{sec:model}). A \emph{block} is a set of points. It \emph{covers} a pair if it contains both points. For $v\ge r\ge2$ let $C(v,r)$ be the smallest number of blocks of size at
most $r$ that cover all pairs of $v$ points. For $m\ge1$ let $V(m,r)$ be the
largest $v$ with $C(v,r)\le m$. In our application $m=k-1$ counts
the other types, and $r$ counts the agents left, including the current one.

\begin{theorem}[Covering formula]\label{thm:cover}
For all $k,n\ge2$,
\[
        \alpha_{k,n}=\frac{1}{\lfloor V(k-1,n)/n\rfloor}.
\]
\end{theorem}

The upper bound follows by applying the first-arrival argument to $V(k-1,n)$ goods.
For the lower bound, put $p=\lfloor V(k-1,n)/n\rfloor$. Given $p$, our policy guarantees
$1/p$ on every sequence in polynomial time (Proposition~\ref{prop:time}).
Whether a polynomial-time policy can attain the same guarantee without being given $p$
remains open.

The policy of \citet[Theorem~7.5]{zhou} guarantees $1/x$ for the positive root $x$ of
$nx^2=x+(n-1)(k-1)$. For fixed $n$, this guarantee already has the optimal leading
term as $k$ grows. The exact formula also determines when every agent can receive
their full MMS and how the guarantee changes with the number of agents.

The policy must relate requests at different times. With $r<n$ agents left, a request can
be obstructed by a cover with blocks of size $r$, while the theorem refers to blocks of size
$n$. The following inequality for covers helps to pass from one to the other.

\begin{theorem}[Growth of pair covers]\label{thm:grow}
For all integers $r\ge2$ and $v\ge5r-3$,
\[
                          C(v+2,r+1)\le C(v,r).
\]
Equivalently, $V(m,r+1)\ge V(m,r)+2$ whenever $V(m,r)\ge5r-3$.
\end{theorem}

For one additional point, $C(v+1,r+1)\le C(v,r)$ holds for all $v\ge r$, since we can add the point to every block
\citep[Section~6.1]{gpk}. We are not aware of a previous statement of the inequality for two points. Some lower bound on $v/r$ is
necessary. For every $s\ge2$ we have $C(13s,4s)=13$ but $C(13s+2,4s+1)=14$
\citep[Theorem~1.31(11)]{gs}.

The formula has two consequences for the role of $n$. The first concerns the smallest
guarantee over all numbers of agents. Define
\[
 \alpha_k=\inf_{n\ge1}\alpha_{k,n},\qquad \nu_m=\max_{r\ge2}\frac{V(m,r)}r .
\]
The maximum exists (Section~\ref{sec:covers}).

\begin{theorem}[Smallest guarantee over all $n$]\label{thm:all}
We have $\alpha_1=1$ and $\alpha_k=1/\lfloor\nu_{k-1}\rfloor$ for every $k\ge2$.
A single polynomial-time policy guarantees $\alpha_k$ for every $n$
without computing $\nu_{k-1}$. For $1$--$6$, $7$--$12$, $13$--$20$,
$21$--$30$ and $31$--$43$ types the values are $1$, $1/2$, $1/3$, $1/4$
and $1/5$, respectively.
\end{theorem}

Table~\ref{tab:thresholds} compares these values with the guarantees for two, three and four
agents.

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.10}
\caption{Smallest number of types $k$ for which the optimal MMS guarantee drops to the fraction shown. The last line refers to the smallest guarantee over all $n$.}
\label{tab:thresholds}
\medskip
\begin{tabular*}{.80\linewidth}{@{}l@{\extracolsep{\fill}}rrrr@{}}
\toprule
Number of agents & $1/2$ & $1/3$ & $1/4$ & $1/5$ \\
\midrule
$n=2$ & 7 & 16 & 29 & 46 \\
$n=3$ & 7 & 13 & 25 & 36 \\
$n=4$ & 7 & 13 & 21 & 36 \\
Smallest over all $n$ & 7 & 13 & 21 & 31 \\
\bottomrule
\end{tabular*}
\end{table}

Second, for fixed $k$ the dependence on $n$ can persist for arbitrarily large $n$.

\begin{theorem}[The guarantee is not monotone in $n$]\label{thm:jump}
For every fixed $k$, the sequence $\alpha_{k,n}$ is eventually periodic in $n$. For $k\le21$ and $n\ge2$ its values are
given in Table~\ref{tab:small}.

Let $t\ge3$ be a prime power and $k=t(t+1)+1$. Then $\alpha_{k,n}=1/t$ whenever $t\mid n$, and $\alpha_{k,n}=1/(t-1)$ for
infinitely many $n$, so the sequence does not converge. The least eventual periods are unbounded as $k$ varies.
\end{theorem}

\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.10}
\caption{The optimal guarantee $\alpha_{k,n}$ for at most $21$ types and all $n\ge2$.}
\label{tab:small}
\medskip
\begin{tabular}{@{}ll@{}}
\toprule
Number of types $k$ & Optimal guarantee $\alpha_{k,n}$ \\
\midrule
$1$ to $6$ & $1$ \\
$7$ to $12$ & $1/2$ \\
$13$ & $1/3$ if $3\mid n$ or $4\mid n$, and $1/2$ otherwise \\
$14$ and $15$ & $1/2$ if $n=2$, and $1/3$ if $n\ge3$ \\
$16$ to $20$ & $1/3$ \\
$21$ & $1/4$ if $4\mid n$, and $1/3$ otherwise \\
\bottomrule
\end{tabular}
\end{table}

Proposition~\ref{prop:least} gives the possible least periods for these prime powers.
By Table~\ref{tab:small}, $13$ is the smallest number of types for which the guarantee fails
to converge. For additive types an extra agent never
raises the guarantee \citep[Lemma~2.2]{zhou}, since one new good worth each type's MMS
accommodates the extra agent.

\paragraph{Individual instances.}
The formula concerns the worst case over instances. For a given instance,
approximating the optimal guarantee
within a factor $k^{1/2-\varepsilon}$ is NP-hard for every fixed
$0<\varepsilon<1/2$, even for two agents (Proposition~\ref{prop:hard}). Without arrivals, the largest fraction of MMS that a given
instance with additive valuations admits has no fully polynomial-time approximation scheme unless $\mathrm P=\mathrm{NP}$ \citep{gupta}.

\paragraph{Additive types.}
For two agents and $k\ge29$, \citet{zhou} determined the exact guarantees
for additive types. They can be smaller than for binary types.
If MMS is
replaced by the truncated proportional share \citep{bef}, which does not round, the covering number again
gives the exact value (Section~\ref{sec:additive-two}).

\paragraph{Computer checks.}
The proof of Theorem~\ref{thm:cover} is computer-assisted. The ancillary scripts use
exact integer or rational arithmetic to check the packing estimates, the covering
constructions and the constants in the policy (Appendices~\ref{app:packing},
\ref{app:static} and~\ref{app:constants}).

\subsection{Proof ideas}\label{sec:ideas}

\paragraph{Reduce the approval sets.}
To guarantee $1/p$ of MMS for a positive integer $p$, a type with MMS $b$ needs
$\lceil b/p\rceil$ approved goods. Before any agent arrives, we can delete approvals
from a type's list provided this integer stays unchanged. In particular, a type with
$1\le b\le p$ can keep just $n$ approved goods. Its reduced MMS is one, and one
approved good still suffices. A type with zero MMS needs no goods.

\paragraph{Preserve the remaining approvals.}
With $r$ agents left, the basic policy keeps at least $r\mu_u$ approved goods for
each type $u$, where $\mu_u$ is its reduced MMS. We call this condition the
\emph{inventory}. It guarantees the last agent their full reduced MMS and hence
the required fraction of their original MMS. The current type, with reduced MMS $b$, sets aside $rb$ remaining approved goods
as candidates. Each other type $u$ marks $r\mu_u$ remaining approved goods. The current bundle may contain
at most $\mu_u$ of these marks.

\paragraph{Find a bundle.}
Let $s$ be the number of goods the current agent needs. Under the hypotheses
of Lemma~\ref{lem:packing}, the only possible obstruction is that $s=2$ and
for each pair of the current type's $rb$ candidates, both goods are marked by some type of reduced MMS one.
When only pairs are forbidden, we find an independent set in the graph of forbidden pairs.
For larger bundles we can often allow one excess mark. We draw one extra candidate and
bound the expected total excess over the limits by a number strictly below two.
Some draw then has excess at most one, so deleting one good suffices.
Appendix~\ref{app:packing} gives a deterministic implementation and handles the cases
$p=1,2$.

\paragraph{Extend a cover.}
Put $t=p+1$. At the target in Theorem~\ref{thm:cover}, $k-1$ blocks of size
at most $n$ cannot cover all pairs of $nt$ points. With $r<n$ agents left, a blocked pair request under the basic policy would guarantee a cover
of $rt$ points by blocks of size at most $r$. Starting from $rt$ points, we would need
to add $t$ points on average per unit increase in block size. Theorem~\ref{thm:grow}
guarantees two under its hypotheses. When no extra blocks are available, the second inventory ensures that
a failed request for two goods would give a cover of at least $nt-2(n-r)$ points.
This leaves just $2(n-r)$ points to add.

If all other types have reduced MMS one and $t\ge5$, we apply
Theorem~\ref{thm:grow} repeatedly, adding two points each time the block size
increases by one. For $t=3,4$ we count incidences separately. When other types
provide additional blocks, we assign new points to the old blocks at random
and use the additional blocks to cover the remaining pairs. This random choice
is used only to prove that a cover exists.

\paragraph{Count copies of a design.}
Group together points that lie in exactly the same blocks. Dividing the size of each
group by $n$ gives a fractional solution of value $v/n$ for a cover of $v$ points.
To attain $\nu_{k-1}n$ points, some optimal fractional solution must give integer
group sizes when scaled by $n$. For $k-1=t(t+1)$ and $t\ge3$, attaining $nt$ points
depends on which planes of order $t$ exist and whether $t$ or $t+1$ divides $n$
(Section~\ref{sec:period}).

\subsection{Related work}\label{sec:related}

\paragraph{Online fair division.}
Without arrivals, binary types always admit an allocation that gives every agent their full MMS \citep{bouveret}. Such an allocation
exists and can be computed in polynomial time even for matroid-rank valuations \citep{barman}. For additive valuations it need not exist
\citep{kpw}.

In the agent-arrival model, \citet[Theorems~3.1 and~3.3]{kms} give a
deterministic guarantee of $1/k$ for additive types and an upper bound
of order $1/\sqrt{k}$, which already holds for binary types. \citet{llmw} study chores. For known binary cost types they show
that every agent can receive exactly their MMS with two types but not always with seven, and ask for which numbers of
types this is possible. For goods, Theorem~\ref{thm:all} gives the answer: exactly for $k\le6$.
Without known types, randomized policies can give guarantees
in probability for sequences fixed in advance, both for additive goods
\citep[Theorem~E.2]{li} and for submodular valuations \citep{chawla}.
Earlier work on arriving agents considers divisible resources \citep{kps}.

In the item-arrival model the agents are fixed and goods arrive
sequentially, see the survey of \citet{aw}. Relevant results include MMS guarantees for goods and chores \citep{zbw}, binary valuations \citep{wang},
and allocation with advance information about MMS \citep{berlin,cz}.

\paragraph{Covers of pairs by few blocks.}
The function $V(m,r)$ has been studied for fixed $m$. \citet{mills} determines when at most $12$ blocks suffice, and
\citet{shiloach} rediscovered the cases of at most six blocks. \citet{millsquint}, \citet{todorov13} and \citet{greig} treat $13$ blocks.
\citet{furedi} writes the function as $n(r,m)$, relates it to
fractional matchings of intersecting hypergraphs, and determines $V(q^2+q+1,r)$ for large $r$ if a
projective plane of order $q$ exists and the remainder of $r$ modulo $q+1$ is at least $\sqrt q$. If suitable planes of order $q$ exist, he also gives
a formula for $V(q^2+q,r)$ and large $r$. This is the case of $k=q(q+1)+1$ types in Theorem~\ref{thm:jump}.
\citet{todorov} and \citet{horsley} prove lower bounds for covers by large blocks, and \citet{alon} discuss the asymptotic
behavior as the number of blocks grows. \citet{gs} survey exact covering numbers. We use
their tables and explicit covers from the repository of \citet{ljcr}.

The quantity $1/\nu_m$ is known as the first \emph{Mills number} \citep{guiduli} and, in distributing data for all-to-all comparison, as the
\emph{data limit} \citep{hkt}. A related problem in MapReduce is to assign inputs so that every pair meets at a machine \citep{afrati}.
\citet{hhs} classify the extremal designs for $m=t(t+1)$, using a theorem of \citet{bmp}. We use this
classification and determine which numbers of copies of the points are possible for a given $n$.

Several recent preprints concern particular values of $m$. \citet{brown} proves a conjecture of F\"uredi that
$\nu_m\le q+2/(2q+1)$ for $m=q^2+q+2$. \citet{valfourteen,valfifteen,valsixteen} determines $V(m,r)$ for $m=14$ and $r\ge7$, for
$m=15$, and for $m=16$ and $r\ge3$. \citet{koch} determines $\nu_m$ for $m=16,17,18,19,24$ and shows that
$16$ blocks of size $9d$ cover all pairs of $31d$ points if and only if $3\mid d$. Proposition~\ref{prop:integer} describes a
similar divisibility condition for $m=t(t+1)$. We do not use the results of these preprints.

\paragraph{Organization.}
Section~\ref{sec:model} proves the covering bound and the hardness result.
Section~\ref{sec:policy} develops the basic policy and the packing lemma and proves Theorem~\ref{thm:all}.
Section~\ref{sec:formula} proves Theorem~\ref{thm:cover}, and Section~\ref{sec:period} proves
Theorem~\ref{thm:jump}. Section~\ref{sec:additive-two} treats
additive types, and Section~\ref{sec:open} gives open questions. The appendices contain the
packing lemma for few constraints, the proof of Theorem~\ref{thm:grow}, bounds on covering
numbers, the numerical estimates, the analysis of covers with $t(t+1)$ blocks, and the distinction between a
single instance and the worst case.

\section{Model and the covering bound}\label{sec:model}

\paragraph{Agents and goods.}
An instance $I$ specifies the number of agents $n\ge1$, a finite set $G$ of
indivisible goods and $k\ge1$ types. Write $[h]=\{1,\ldots,h\}$ for any
positive integer $h$. Type $u\in[k]$ approves the goods in $S_u\subseteq G$
and values a bundle $A\subseteq G$ at $v_u(A)=|A\cap S_u|$. Write
$w_u=|S_u|$. The allocator knows $I$ before the first agent arrives.
Distinct types may have the same approval set. Every sequence $\sigma\in[k]^n$
is possible, so types may repeat or never appear.

A \emph{policy} is a deterministic rule that uses $I$ and the revealed prefix
$\sigma_1,\ldots,\sigma_j$ to choose a bundle $\pi_j(\sigma_1,\ldots,\sigma_j)$
for agent $j$. The allocator learns $\sigma_j$ upon arrival and immediately
and irrevocably assigns this bundle. It may be empty and can contain only
remaining goods. The last agent receives all remaining goods. We measure
preprocessing time and time per arrival in bit operations, with the approval
sets given explicitly. Fixed orders on goods and types resolve all ties.

\paragraph{Shares.}
The \emph{maximin share} (MMS) of type $u$ \citep{budish} is
\[
 \mu_u=\max_{(A_1,\ldots,A_n)}\min_{j\in[n]}v_u(A_j)
      =\Bigl\lfloor\frac{w_u}n\Bigr\rfloor ,
\]
where the maximum is over partitions of $G$ into $n$ possibly empty bundles. An
even split of the approved goods attains the last value, and no partition can
give every bundle more than the average. We always use the original $G$ and
$n$, also after some goods have been allocated.

\paragraph{Guarantees.}
Let $\score(\pi,I,\sigma)$ be the largest $\theta\in[0,1]$ such that
\[
 v_{\sigma_j}\bigl(\pi_j(\sigma_1,\ldots,\sigma_j)\bigr)\ge
 \theta\mu_{\sigma_j}\qquad(j\in[n]).
\]
A type with MMS zero imposes no requirement. If all types on the sequence
have MMS zero, the score is one. We study
\[
 \alpha_{k,n}=\inf_I\max_\pi\min_{\sigma\in[k]^n}\score(\pi,I,\sigma),
\]
where $I$ ranges over all instances with $k$ types and $n$ agents.
The policy can depend on the instance. To show that a policy fails, we may
choose the next type after seeing its last decision. Simulating this
deterministic policy then gives a fixed sequence on which it fails.
For one agent the guarantee is one.

We consider only deterministic policies. Suppose that a randomized policy attains a fraction with probability one on every fixed
sequence. There are finitely many sequences, so some deterministic policy in its support attains the fraction on all of them, and
the optimum is again $\alpha_{k,n}$. If the adversary observes the allocated bundles, no larger fraction can be guaranteed with
any positive probability \citep[remarks in Section~2]{zhou}. Guarantees that hold only with a given probability on sequences fixed
in advance are a different problem.

\subsection{Covering pairs}\label{sec:covers}

For integers $v\ge r\ge2$, let $C(v,r)$ be the fewest blocks of size
at most $r$ needed to cover all unordered pairs of distinct points in a
$v$-point set. We can enlarge each block to size $r$ within the point set.
For $k\ge2$ put $m=k-1$ and define
\begin{equation}\label{eq:capacity}
 V(m,r)=\max\{v\ge r:C(v,r)\le m\},\qquad
 \nu_m=\max_{r\ge2}\frac{V(m,r)}r.
\end{equation}
The first maximum exists since one block suffices for $r$ points and $m$
blocks cover at most $m\binom r2$ pairs.

A simple count bounds covering numbers from below. In a cover of $v$ points by $m$ blocks of size at most $r$,
a block through a given point contains at most $r-1$ of the other $v-1$ points. Every point
thus lies in at least $\lceil(v-1)/(r-1)\rceil\ge\lceil v/r\rceil$ blocks. Counting the pairs of
a point and a block that contains it gives
\begin{equation}\label{eq:count}
      mr\ge v\left\lceil\frac{v-1}{r-1}\right\rceil ,\qquad\text{in particular}\qquad
      \lambda\lceil\lambda\rceil\le m\quad\text{for }\lambda=\frac vr .
\end{equation}
For $v=rt$ with an integer $t\ge1$ this shows
\begin{equation}\label{eq:degree}
 C(rt,r)\ge T_r(t):=t\left\lceil\frac{rt-1}{r-1}\right\rceil
         =t\left(t+\left\lceil\frac{t-1}{r-1}\right\rceil\right),
\end{equation}
which is at least $t(t+1)$ for $t\ge2$ and does not increase with $r$.

Both numbers have a dual description. Number the blocks from $1$ to $m$, adding
empty blocks as needed, and record each point by the set $F\subseteq[m]$ of
blocks containing it. Any two of these sets intersect because some block
contains both points. Counting how often each set occurs
leads to a linear program. Its value is the fractional matching number of
an intersecting family. According to \citet[Section~3]{furedi}, \citet{mills} already proved that $V(m,n)/n$ converges to its maximum as $n\to\infty$.

\begin{lemma}[{F\"uredi~[\citealp[Theorem~3.1]{furedi}]}]\label{lem:furedi}
For every $m\ge1$ the maximum defining $\nu_m$ exists, and
\begin{equation}\label{eq:nu}
 \nu_m=\max_{\mathcal F}\max_{x\ge0}
 \Bigl\{\sum_{F\in\mathcal F}x_F:
        \sum_{F\in\mathcal F:\,j\in F}x_F\le1
          \quad(j\in[m])\Bigr\},
\end{equation}
where $\mathcal F$ ranges over the families of pairwise intersecting nonempty
subsets of $[m]$. Moreover, for every $n\ge2$,
\begin{equation}\label{eq:linear}
                 \nu_mn-m<V(m,n)\le\nu_mn .
\end{equation}
\end{lemma}
\begin{proof}
Let $\nu$ be the right side of~\eqref{eq:nu}. There are finitely many families, and
the linear programs are bounded since every $F$ is nonempty. Taking $\mathcal F=\{\{1\}\}$ shows
$\nu\ge1$. Given a cover of $V(m,n)$ points by $m$ blocks of size at most $n$, give each
point weight $1/n$ and add the weights of points with the same set $F$. Every
block has weight at most one, so $V(m,n)/n\le\nu$.

Conversely, choose a family and a basic optimal solution $x$ of value $\nu$. It has at
most $m$ positive entries. Take $\lfloor nx_F\rfloor$ points for each
$F\in\mathcal F$ and put each of them into the blocks in $F$. Every block has at
most $n$ points. Any two points share a block since $\mathcal F$ is an
intersecting family of nonempty sets. Rounding loses less than one for each of at
most $m$ positive entries, so there are more than $\nu n-m$ points. Hence
$V(m,n)>\nu n-m$, which also holds if there are fewer than $n$ points because $V(m,n)\ge n$. If
$n$ is a common denominator of the rational numbers $x_F$, nothing is lost and
$V(m,n)=\nu n$. So the maximum defining $\nu_m$ exists and equals $\nu$.
\end{proof}

\subsection{What the first agent can take}\label{sec:bound}

\begin{lemma}[Covering bound]\label{lem:upper}
If $k\ge2$, $v\ge n\ge2$ and $C(v,n)\le k-1$, then
\[
 \alpha_{k,n}\le\frac{1}{\lfloor v/n\rfloor}.
\]
\end{lemma}
\begin{proof}
Take a cover on $v$ points and use the points as goods. The first agent has
a type that approves exactly these goods. Give each of the $m$ other types
one block, adding empty blocks if necessary. Each such type approves the
goods in its block. Add private goods approved only by that type until it
approves exactly $n$ goods. Its MMS is then one.

The first agent has MMS $\lfloor v/n\rfloor$. If they receive at most one
point, the bound follows. Otherwise some block contains two of the points they receive. Let all $n-1$ later
agents have the type for that block. At most $n-2$ goods they approve remain,
so at least one of them receives value zero.
\end{proof}

Taking $v=V(m,n)$ proves the upper bound in Theorem~\ref{thm:cover}.
\subsection{The guarantee on a given instance}\label{sec:hard}
For two agents we can make the best first bundle encode a largest
\emph{independent set} of a graph, a set of vertices containing no edge.
For $F\ge1$, a factor-$F$ approximation returns a guarantee between the optimum divided
by $F$ and the optimum.

\begin{proposition}[Single instances are hard]\label{prop:hard}
For every fixed $0<\varepsilon<1/2$, even for two agents, it is NP-hard to
approximate the optimal guarantee of a given binary instance within a factor
$k^{1/2-\varepsilon}$. For $k\ge2$, the simple policy of
\citet[Theorem~7.5]{zhou} guarantees at least $1/\sqrt{k-1}$
on every instance, so the exponent $1/2$ is best possible
for polynomial-time policies unless $\mathrm P=\mathrm{NP}$.
\end{proposition}

\begin{proof}
Take a graph on $2b$ vertices, $b\ge1$, with largest independent set of size $h$.
The vertices are goods. One type approves all goods and has MMS $b$. Each
edge gives a type approving just its endpoints, with MMS one. The optimum
is $\min\{1,h/b\}$. Indeed, if the all-goods type goes first, taking both
endpoints of any edge leaves its type nothing, giving the upper bound.
Give this first agent $\min\{b,h\}$ vertices of a largest independent set.
If an edge type goes first instead, give them one endpoint. Either way,
at least $b$ goods and one endpoint of every edge remain.

To remove the cap, start with any graph on $N\ge2$ vertices. Add $N$
mutually adjacent vertices joined to every old vertex. This preserves $h$
and gives $b=N$. Multiplying an approximate guarantee by $N$ approximates
$h$ within the same factor. A policy guaranteeing a fraction $\theta>0$
gives at least $N\theta$ independent vertices in its first bundle for the
all-goods type. If this set contains a new vertex,
it is a singleton and any old vertex works instead.

Since $k\le(2N)^2$, the factor
is at most $(2N)^{1-2\varepsilon}\le N^{1-\varepsilon}$ for large $N$.
Approximating $h$ this well is NP-hard by complementation and
\citet[Theorem~1.1]{zuckerman}, who derandomized the reduction of \citet{hastad}.
The matching exponent follows from the simple policy
since the optimum is at most one.
\end{proof}

\section{A basic policy}\label{sec:policy}

This section gives one simple policy. It proves Theorem~\ref{thm:all}, and
Theorem~\ref{thm:cover} for three and four agents. Throughout, $m=k-1\ge1$, and $1/p$ is the
fraction that we want to guarantee, where $p$ is a positive integer. An agent whose type has
MMS $b$ then needs $\lceil b/p\rceil$ approved goods.

\subsection{Inventories}\label{sec:inventory}

\paragraph{Types with small MMS.}
Before the first arrival, for each type whose MMS lies between $1$ and
$\min\{p,3\}$, retain exactly $n$ of its approvals. Removing an approval
changes only that type's list. The good remains available to every type.
All other lists are unchanged. We call the MMS of a type after this step its \emph{reduced MMS}.
For the types whose lists we shortened, the reduced MMS is one, and the number of approved goods needed to attain
the target is one before and after the reduction.

Throughout this section, $S_u$ denotes the retained approval set and
$\mu_u=\lfloor |S_u|/n\rfloor$ the reduced MMS. We evaluate the guarantee against
the original MMS. Types with zero MMS impose no constraints and receive the empty
set before the last arrival.

\paragraph{Inventory.}
Let $R$ be the set of remaining goods and $r$ the number of agents left,
including the current agent. The basic policy maintains
\begin{equation}\label{eq:inventory}
                       |S_u\cap R|\ge r\mu_u\qquad(u\in[k]).
\end{equation}
Initially $|S_u|\ge n\mu_u$. At $r=1$ the last agent receives all of $R$,
hence at least their reduced MMS, which suffices for the target.

\paragraph{Safe sets.}
Suppose $r\ge2$ and the current type has positive reduced MMS $b$.
Choose $rb$ of its remaining approved goods as \emph{candidates}.
Every other type $u$ with positive reduced MMS \emph{marks} $r\mu_u$ of its remaining
approved goods. A set of candidates is \emph{safe} if it contains at most
$\mu_u$ goods marked by each such type $u$. The policy also requires that
the bundle contain at most $b$ goods.

Giving a safe bundle of at most $b$ goods preserves~\eqref{eq:inventory}.
Each other type $u$ keeps at least $(r-1)\mu_u$ of its marked goods,
and the current type keeps at least $rb-b$ approved goods.

\paragraph{Basic policy.}
For a positive-share arrival with $r\ge2$, each other type with positive MMS
imposes one constraint. With at most twelve constraints, use dynamic programming to
find a largest safe set of at most $b$ candidates. Otherwise, test singles and pairs,
build an independent set greedily, and try one deletion for each target size from
five to $b$. Give the largest safe set of at most $b$ candidates found by these rules.
Appendix~\ref{sec:implement} implements the deletion rule deterministically by conditional
expectations. Give the last agent all remaining goods.

Only the initial reduction uses $\min\{p,3\}$. The search tries the relevant sizes
without knowing $p$. To guarantee $1/p$, it suffices to find at least
$\lceil b/p\rceil$ goods at each positive-share arrival before the last.
The next lemma gives conditions under which a set of this size exists.
Appendix~\ref{sec:implement} proves that the procedure finds one under
those conditions.

\subsection{The packing lemma}\label{sec:packing}

When does a safe set of the required size exist? Each other type with positive MMS gives one constraint. Its
\emph{capacity} is the number of its marks that we may take. We allow the following number of
constraints. For each integer $p\ge1$ put
\begin{equation}\label{eq:budget}
 M(p)=\begin{cases}
 12 & p=2,\\
 (p+1)\lfloor3(p+1)/2\rfloor-1 & p\ne2 .
 \end{cases}
\end{equation}
For $p\ne2$ this is one less than the smallest number of triples that cover all
pairs of $3(p+1)$ points \citep[Theorem~1.24]{gs}.

\begin{lemma}[Packing]\label{lem:packing}
Let $p\ge1$, $b\ge0$ and $r\ge2$ be integers. There are $rb$ candidates and at most
$M(p)$ constraints. Each constraint has an integer capacity $a$, where $a=1$ or $a>\min\{p,3\}$, and marks
at most $ra$ candidates. A set is safe if it contains at most $a$ marked
candidates for each constraint of capacity $a$. A safe set of size
$s=\lceil b/p\rceil$ exists unless $s=2$ and the constraints of capacity
one cover every pair.
\end{lemma}

For $s\le1$ any $s$ candidates are safe. A pair
can violate only a constraint of capacity one, and it does so exactly when both goods are marked.
So the lemma holds for $s\le2$. We prove it for $p\ge3$ in the next two subsections. The cases
$p=1$ and $p=2$, with at most five and twelve constraints, are in
Appendix~\ref{app:packing}.

For $s\ge3$ write
\begin{equation}\label{eq:candidates}
                    D=p(s-1)+1,\qquad N=rb\ge rD .
\end{equation}
The inequality holds since $s-1<b/p$ gives $b\ge p(s-1)+1$. Constraints of capacity at least
$s$ hold for every set of size $s$, so we ignore them.

\subsection{Three or four goods}\label{sec:few-goods}

Let $p\ge3$ and $s\in\{3,4\}$. The remaining constraints have capacity one, because all other
capacities are at least four. We need $s$ candidates such that no two are marked by the same
constraint. The following form of Tur\'an's theorem provides them.

\begin{lemma}\label{lem:independent}
Let $\mathcal A$ be a family of $\ell$ sets of at most $r$ candidates each. Let $s\ge2$ and $D\ge s$ be integers
with $D^2\ge(s-1)\ell$. If there are at least $rD$ candidates, then some $s$ of them have the property that no two lie in a
common member of $\mathcal A$.
\end{lemma}
\begin{proof}
Join two candidates by an edge if they lie in a common member of $\mathcal A$. This graph has $N\ge rD$ vertices and
at most $\ell\binom r2$ edges. Choose a vertex of minimum degree, delete it and its neighbors, and repeat. The chosen vertices are
independent, and their number is at least \citep{Caro,Wei}
\[
 \frac{N}{1+\ell r(r-1)/N}\ge\frac{rD^2}{D+\ell(r-1)} .
\]
The right side is greater than $s-1$, since
\[
 rD^2-(s-1)\bigl(D+\ell(r-1)\bigr)=(r-1)\bigl(D^2-(s-1)\ell\bigr)+D(D-s+1)>0 .\qedhere
\]
\end{proof}

The lemma applies with $\ell\le M(p)$. In fact, for all $p\ge2$ and $s\ge3$ we have
\begin{equation}\label{eq:turan}
 \frac{D^2}{s-1}>p^2(s-1)+2p\ge2p^2+2p\ge M(p) .
\end{equation}
The last inequality is an equality for $p=2$. For $p\ge3$ it follows from
$M(p)\le\frac32(p+1)^2-1$ and $p^2-2p-1>0$.

\subsection{Five or more goods}\label{sec:delete}

Let $p\ge3$ and $s\ge5$. If we draw exactly $s$ candidates at random, we must avoid every violation. Drawing
$s+1$ instead lets us tolerate one mark too many, because we may delete one good.

Draw a uniform set of $s+1$ candidates. This is possible since $N\ge2b\ge2s$. For a constraint of
capacity $a<s$ let $X$ be the number of marked candidates in the draw.
Its \emph{excess} is $(X-a)_+=\max\{X-a,0\}$. Let $Z$ be the sum of
the excesses. If $\mathbb E Z<2$, then some draw has $Z\le1$.
For $Z=0$ delete any good. For $Z=1$ exactly one constraint has excess
one. Delete a good that it marks. The remaining $s$ goods are safe.

\paragraph{The cost of one constraint.}
If $X>a$, fix $a$ of the marked goods in the draw and adjoin
each of the others in turn. This gives $X-a$ distinct subsets of size $a+1$. Hence
\begin{equation}\label{eq:excess}
 \mathbb E (X-a)_+
 \le \mathbb E\binom{X}{a+1}
 \le \binom{s+1}{a+1}\left(\frac{a}{D}\right)^{a+1}
 =: B_a .
\end{equation}
For the second inequality, note that $a+1$ given places of the draw all contain marked goods with
probability at most $(K/N)^{a+1}$, where $K\le ra$ is the number of marked candidates.

\paragraph{Capacity one is most costly.}
For $1\le a\le s-2$ we have
\[
 \frac{B_{a+1}}{B_a}
 =\frac{s-a}{D}\cdot
   \frac{a+1}{a+2}\left(1+\frac1a\right)^{a+1}<1 .
\]
The first factor is at most $(s-1)/(3(s-1)+1)<1/3$. The product of the other two
is less than three. For $a\le4$ it is $\frac83$, $\frac{81}{32}$, $\frac{1024}{405}$ and
$\frac{15625}{6144}$. For $a\ge5$ use $(1+1/a)^{a+1}\le(6/5)^6<3$, since this power decreases with $a$. So
$B_a\le B_1=\binom{s+1}2/D^2$ for all $a<s$.

\paragraph{Summing over the constraints.}
Let $p\ge4$. Then $M(p)\le\frac{17}8p^2$. Indeed, $M(4)=34$ and $M(5)=53$, and for $p\ge6$ we have
$M(p)/p^2\le\frac32(1+1/p)^2\le\frac{49}{24}$. Since $D>p(s-1)$,
\[
 \mathbb E Z\le M(p)B_1
 \le\frac{17}{8}\cdot\frac{(s+1)s}{2(s-1)^2}
 \le\frac{255}{128}<2 .
\]
The third inequality is an equality at $s=5$, and the fraction decreases with $s$.

Let $p=3$, so $M(3)=23$ and $D=3s-2$. For $s\ge6$ we get
$\mathbb EZ\le23\binom{s+1}2/D^2\le\frac{483}{256}<2$. Let $s=5$, so $D=13$. All capacities below five are one or
four. If all of them are one, Lemma~\ref{lem:independent} applies by~\eqref{eq:turan}. Otherwise
\[
 \mathbb EZ\le22B_1+B_4=22\cdot\frac{15}{169}+6\Bigl(\frac4{13}\Bigr)^5<2 .
\]
This proves Lemma~\ref{lem:packing} for $p\ge3$.

\subsection{When the basic policy fails}\label{sec:blocked}

\begin{lemma}\label{lem:blocked}
Suppose that $m\le M(p)$ and that the basic policy gives an agent with $r\ge2$ agents left fewer than $\lceil b/p\rceil$ approved
goods, where $b$ is the reduced MMS of their type. Then at least $C(r(p+1),r)$ other types have reduced MMS one. The
original MMS of each of these types lies between $1$ and $\min\{p,3\}$.
\end{lemma}
\begin{proof}
The procedure in Appendix~\ref{sec:implement} finds a safe set of size $\lceil b/p\rceil$ if the packing lemma provides
one. So $\lceil b/p\rceil=2$, and the sets marked by the other types with reduced MMS one cover all pairs of the $rb$
candidates. Since $rb\ge r(p+1)$, we may choose $r(p+1)$ candidates and intersect each marked set
with them. The resulting blocks have size at most $r$ and cover every pair of the chosen candidates. The last statement follows from the definition of the reduction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
For $k=1$ an even split of the approved goods gives $\alpha_1=1$. Let $k\ge2$ and put
$p=\lfloor\nu_m\rfloor$ and $t=p+1$. The maximum defining $\nu_m$ is attained at some $n$. For this $n$,
Lemma~\ref{lem:upper} gives $\alpha_{k,n}\le1/p$.

For the lower bound we use the basic policy. Since
$\nu_m<t$, we have $V(m,r)<rt$ and thus
\begin{equation}\label{eq:uniform}
                         C(rt,r)>m\qquad\text{for all }r\ge2 .
\end{equation}
At $r=3$ this reads $m<t\lfloor3t/2\rfloor$ \citep[Theorem~1.24]{gs}, so $m\le M(p)$. If the policy failed to
guarantee $1/p$, then Lemma~\ref{lem:blocked} would give at least $C(rt,r)$ types other than the current one, so $C(rt,r)\le m$,
a contradiction.

The policy needs only $\min\{p,3\}$. If $\nu_m\ge t$ for an integer $t\ge2$, then
$C(rt,r)\le m$ for some $r$, and~\eqref{eq:degree} gives $m\ge t(t+1)$. On the other hand, $C(4,2)=6$ and $C(9,3)=12$. Hence $\min\{p,3\}$ is $1$ for $m\le5$, $2$ for $6\le m\le11$ and $3$ for $m\ge12$. The policy
runs in polynomial time by Appendix~\ref{sec:implement}.

It remains to compute $\lfloor\nu_m\rfloor$ for $m\le42$. As we have just seen, $\nu_m\ge t$ requires $m\ge t(t+1)$.
\citet[Theorem~1.4(b)]{hhs} show that $\nu_m=t$ for $m=t(t+1)$ if and only if an
affine plane or an almost projective plane of order $t$ exists. We define these planes in
Section~\ref{sec:tight}. Affine planes exist for every prime power $t$, in particular
for $t=2,3,4,5$. For $t=6$ neither plane exists
\citep[Theorems~4.11 and~4.12]{hhs}, so $\nu_{42}<6$. Hence $\lfloor\nu_{k-1}\rfloor$
equals $1,2,3,4,5$ for $k$ in the five ranges of the theorem.
\end{proof}

For three and four agents the covering numbers are known, and the same argument gives the exact guarantee.

\begin{proposition}[Three and four agents]\label{prop:three-four}
Let $n\in\{3,4\}$ and $p\ge1$. If $T_n(p)\le k-1<T_n(p+1)$, then $\alpha_{k,n}=1/p$, and the basic policy attains it. This
proves Theorem~\ref{thm:cover} for three and four agents.
\end{proposition}
\begin{proof}
Put $t=p+1$. The exact values of $C(v,3)$ and $C(v,4)$ \citep[Theorems~1.24 and~1.25]{gs} give $C(nt,n)=T_n(t)$. For
blocks of size four the exceptions are $v=7,9,10,19$, and none is a multiple of four. So $\lfloor V(m,n)/n\rfloor=p$, and
Lemma~\ref{lem:upper} gives the upper bound. We have $m<T_n(t)\le T_3(t)=t\lfloor3t/2\rfloor$, so
$m\le M(p)$. If the basic policy failed with $r\le n$ agents left, Lemma~\ref{lem:blocked} and~\eqref{eq:degree} would give
$m\ge C(rt,r)\ge T_r(t)\ge T_n(t)$, a contradiction.
\end{proof}

\section{The covering formula}\label{sec:formula}

We now prove the lower bound in Theorem~\ref{thm:cover}. Fix $k,n\ge2$ and put
\begin{equation}\label{eq:target}
 m=k-1,\qquad p=\left\lfloor\frac{V(m,n)}n\right\rfloor,\qquad t=p+1 .
\end{equation}
Then $p\ge1$ because $V(m,n)\ge n$. Since $V(m,n)<nt$, we also have
\begin{equation}\label{eq:below}
                              m<C(nt,n).
\end{equation}
We need a policy that guarantees every agent at least $1/p$ of their MMS. For two agents a block is
a pair, so $C(v,2)=\binom v2$, and such a policy is known \citep[Theorem~7.2]{zhou}. Three and four
agents are covered by Proposition~\ref{prop:three-four}. \emph{In the rest of this section let $n\ge5$.}

We first verify the hypothesis $m\le M(p)$ of Lemma~\ref{lem:blocked}.
A failure of the basic policy would then give a cover of $rt$ points by at most
$m$ blocks of size $r$, where $r$ agents remain. For $r=n$ this contradicts
\eqref{eq:below}. For $r<n$, we strengthen the inventory for types that need
two goods. This will allow us to extend the cover obtained at a failure to a
cover of $nt$ points by at most $m$ blocks of size at most $n$.

\subsection{Reducing the instance}\label{sec:reduce}

First we bound the number of types. Define
\begin{equation}\label{eq:Mt}
 M_2=5,\quad M_3=12,\quad M_4=21,\quad M_6=48,\qquad
 M_t=t\lfloor3t/2\rfloor-1\quad(t=5\text{ or }t\ge7).
\end{equation}

\begin{lemma}[Upper bounds on covering numbers]\label{lem:static}
For all integers $n\ge5$ and $t\ge2$ we have $C(nt,n)\le M_t+1$.
Moreover, $C(4n,n)\le21$ for $n\ge11$.
\end{lemma}

Appendix~\ref{app:static} gives the constructions. By~\eqref{eq:below} we have
$m\le M_t$, and comparing~\eqref{eq:Mt} with~\eqref{eq:budget} shows $M_t\le M(p)$.

We start from the original approval sets and replace the reduction in
Section~\ref{sec:policy} by the following one. Whenever we invoke the basic policy
in this section, we use these reduced lists. Only the list of the type
being reduced changes. We preserve its demand, the least number of approved
goods needed to attain $1/p$ of its original MMS.
\begin{itemize}
\item a type with MMS between $1$ and $p$ keeps exactly $n$ approved goods. Its MMS is now one. We
call it a \emph{unit type}.
\item a type with MMS between $p+1$ and $2p$ keeps exactly $nt$ approved goods. Its MMS is now $t$, and
an agent of this type needs two goods.
\end{itemize}
All other types keep their approved goods. In the remainder of this section,
MMS refers to the reduced lists. Each positive MMS is now one, $t$ or at
least $2p+1$. A zero-share type contributes no constraint and receives the
empty set before the last arrival. It still counts toward $k$.

Let $U$ be the number of unit types. If $U<t(t+1)$, the basic policy guarantees $1/p$, by
Lemma~\ref{lem:blocked} and~\eqref{eq:degree}. If all types are unit types, every agent needs only one good, and the
basic policy again suffices. We may therefore assume
\begin{equation}\label{eq:range}
 t(t+1)\le U\le m\le M_t,\qquad d:=m-U\ge0 .
\end{equation}
Since $M_2<6$, this requires $t\ge3$, and $d=0$ if $t=3$. If the current type is not a unit type, the other $m$ types are
the $U$ unit types and $d$ further types.

\subsection{A second inventory}\label{sec:second}

Suppose a type of MMS $t$ needs two goods and every pair it approves
would leave some unit type with fewer than $r-1$ approved goods.
The $U$ unit types then cover all pairs of its remaining approved goods.
We have $d$ additional blocks available to extend this cover. To retain
enough points for the extension, we limit losses among \emph{marked}
approvals of each type of MMS $t$. When an agent receives three or more goods, each type of MMS $t$ may lose at most $c$
marks, where
\begin{equation}\label{eq:c}
 c=\begin{cases}
  2 & d=0,\\
  3 & 1\le d\le4,\ \text{or } d\ge5\text{ and }t\le6,\\
  4 & 5\le d\le16\text{ and }t\ge7,\\
  \max\bigl\{5,\bigl\lfloor\sqrt{d/2}\bigr\rfloor\bigr\} & d\ge17\text{ and }t\ge7.
 \end{cases}
\end{equation}
The choice of $c$ balances two requirements. A larger limit makes it easier to find three or more goods. A smaller limit
leaves more points at a failed request for two goods, so the extension has to add fewer points. It adds them in $c$ groups
of equal size (Section~\ref{sec:complete}). For $c\ge6$ this needs fewer than $2c^2$ additional blocks, and
$2c^2\le d$ if $c\le\sqrt{d/2}$. For small $d$ we choose $c$ such that the available $d$ blocks still suffice.

A type that still approves many goods cannot be in this situation. To make this precise, let $\Lambda$ be the largest
real number $\lambda$ with $\lambda\lceil\lambda\rceil\le U$. By~\eqref{eq:count}, if $U$ blocks of size at most $r$ cover
all pairs of $W\ge r$ points, then $W\le\Lambda r$. Lemma~\ref{lem:constants} below shows
\begin{equation}\label{eq:order}
                          c<t\le\Lambda .
\end{equation}
For a type with MMS $t$, either of two thresholds suffices. With $nt-c(n-r)$
goods we have enough points to extend a cover if a pair request fails.
With $\lfloor\Lambda r\rfloor+1$ goods the unit types cannot cover every pair,
so the request cannot fail. We therefore use the smaller threshold.

With $r$ agents left, the policy maintains the following numbers of remaining approved goods:
\begin{itemize}
\item at least $r$ for every unit type,
\item at least $\gamma(r):=\min\bigl\{nt-c(n-r),\ \lfloor\Lambda r\rfloor+1\bigr\}$ for every type with MMS $t$,
\item at least $r\mu_u$ for every type $u$ with MMS $\mu_u\ge2p+1$.
\end{itemize}
These conditions hold initially, since $\gamma(n)\le nt$. Both terms in the definition of $\gamma$ decrease by at least $c$ when $r$
decreases by one, because $\Lambda\ge c$. As $c<t\le\Lambda$, we thus have
\begin{equation}\label{eq:gamma}
          \gamma(r)\ge\gamma(r-1)+c\quad(r\ge2)\qquad\text{and}\qquad\gamma(r)\ge rt\quad(1\le r\le n) .
\end{equation}

\paragraph{Policy with two inventories.}
Suppose $r\ge2$ agents are left and the current type has positive MMS $b$.
Put $s=\lceil b/p\rceil$.
\begin{itemize}
\item If $s=1$, give one remaining approved good.
\item If $s=2$, test every pair of remaining goods approved by the current type. Give a pair after which every unit type
still has at least $r-1$ approved goods. This test uses the actual inventory of each
unit type. Only a unit type with exactly $r$ approved goods left can rule out a pair,
and it does so precisely when it approves both goods. We call a pair that passes the test \emph{suitable}.
\item If $s\ge3$, choose $rb$ remaining approved goods as candidates. Each other type with positive MMS marks remaining approved goods.
A unit type marks $r$ goods and has limit one. A type with MMS $t$ marks
$\gamma(r-1)+c$ goods and has limit $c$. A type $u$ with $\mu_u\ge2p+1$
marks $r\mu_u$ goods and has limit $\mu_u$. Give $s$ candidates containing
at most the specified number of marks of each type.
\end{itemize}
The last agent receives all remaining goods.

\begin{lemma}\label{lem:second}
If the policy finds the required goods at every step, it guarantees $1/p$. If it finds no
suitable pair with $r$ agents left, then $r<n$, and $U$ blocks of size at most $r$ cover all
pairs of $nt-c(n-r)$ points.
\end{lemma}
\begin{proof}
An empty allocation preserves all three conditions. For a positive-share
arrival, the current type loses two goods if $b=t$ and at most $b$ otherwise.
Its condition allows this by~\eqref{eq:gamma} and $c\ge2$.
For $s\le2$ the choice protects every unit type, and every other type loses
at most two goods. For $s\ge3$ the limits leave at least $r-1$ marked goods
for each unit type and at least $(r-1)\mu_u$ for each type with
$\mu_u\ge2p+1$. A type of MMS $t$ keeps at least
$\gamma(r-1)+c-c=\gamma(r-1)$ marked goods, irrespective of how many
unmarked goods it loses. Thus the three conditions hold at the next arrival.
The last agent receives at least their reduced MMS since $\gamma(1)\ge t$.
The reduction preserves every original demand.

Suppose no suitable pair exists. Let $W$ be the number of remaining goods that the current type approves. For each unit type with exactly $r$ remaining approved goods, intersect those goods with the $W$ goods.
Use an empty block for each other unit type. These $U$ blocks have size at most $r$ and cover all pairs of the $W$ goods. Hence $W\le\Lambda r$. Since
$W\ge\gamma(r)$, the definition of $\gamma$ gives $W\ge nt-c(n-r)$. Restrict the cover to any $nt-c(n-r)$ of these goods.
For $r=n$ this would give $C(nt,n)\le U\le m$,
contradicting~\eqref{eq:below}.
\end{proof}

It remains to show that the required bundles of three or more goods exist and that a suitable pair always exists.

\subsection{Three or more goods}\label{sec:large-bundles}

Let $s\ge3$. As before put $D=p(s-1)+1\le b$ and $N=rb\ge rD$. A limit of at least $s$ cannot be exceeded.

If $s\le c$ or $d=0$, only the limits of the unit types matter. Indeed, $c\le p$, and for $d=0$ all other types are unit types.
Since $U\le M(p)$, the set exists by Lemma~\ref{lem:independent} and~\eqref{eq:turan}.

Now let $s>c$ and $d\ge1$. Then $t\ge4$, $p\ge3$ and $c\ge3$. The number of marks of a type with MMS $t$ is
\[
 \gamma(r-1)+c\le\Lambda(r-1)+1+c\le\Lambda r .
\]
We use one deletion as in Section~\ref{sec:delete}, except for $c=3$ and $s\le6$. In that case we draw exactly $s$ candidates and use
the following bound.

\begin{lemma}\label{lem:avoid}
Suppose that $e$ pairs among $N$ candidates are forbidden, and let $2\le s\le N$. A uniform set of $s$ candidates contains no forbidden
pair with probability at least
\begin{equation}\label{eq:clique}
 \prod_{j=1}^{s-1}\left(1-\frac{2je}{N(N-j)}\right),
\end{equation}
provided that all factors are positive.
\end{lemma}
\begin{proof}
Let $x_i$ be the number of sequences of $i$ distinct candidates without a forbidden pair.
\citet[inequality~(10)]{moon} show that
\[
 \frac{x_{i+1}}{x_i}\ge\frac1{i-1}\Bigl(i\,\frac{x_i}{x_{i-1}}-N\Bigr)
 \qquad\text{for }i\ge2\text{ with }x_i>0 .
\]
We have $x_1=N$ and $x_2/x_1=N-(1+2e/N)$. By induction, $x_{i+1}/x_i\ge N-i(1+2e/N)$ for
$1\le i<s$. These numbers are positive, since $N-j(1+2e/N)$ is $N-j$ times the factor for $j$ in~\eqref{eq:clique}. Dividing
$x_s$ by the number $N(N-1)\cdots(N-s+1)$ of all sequences proves the claim.
\end{proof}

\begin{lemma}\label{lem:bundles}
Let $s>c$ and $d\ge1$. The required $s$ candidates exist if
\begin{equation}\label{eq:delete-test}
 \max\{(U+d)\beta,\ U\beta+d\beta'\}<2,\qquad
  \beta=\binom{s+1}2\frac1{D^2},\quad
  \beta'=\binom{s+1}{c+1}\Bigl(\frac\Lambda D\Bigr)^{c+1}.
\end{equation}
For $c=3$ and $s\in\{4,5,6\}$ they also exist if
\begin{equation}\label{eq:pair-test}
 (s-1)U<D^2\qquad\text{and}\qquad
  \prod_{j=1}^{s-1}\Bigl(1-\frac{jU}{D^2}\Bigr)
  >d\binom s4\Bigl(\frac\Lambda D\Bigr)^4 .
\end{equation}
\end{lemma}
\begin{proof}
Draw $s+1$ candidates uniformly without replacement, and define the excess over a limit as in Section~\ref{sec:delete}. By~\eqref{eq:excess}
and the comparison that follows it, a unit type and a type with MMS at least $2p+1$ have expected excess at most $B_1=\beta$. A type with MMS
$t$ has limit $c$ and marks at most $\Lambda r$ of the $N\ge rD$ candidates. The proof of~\eqref{eq:excess}
bounds its expected excess by $\beta'$. If $i\le d$ types have MMS $t$, the expected total excess is at most
$(U+d-i)\beta+i\beta'$. This is linear in $i$ and hence below two by~\eqref{eq:delete-test}. So some draw has total excess at most one, and we delete
one good.

Now let $c=3$ and $s\le6$. Types with MMS at least $2p+1\ge7$ cannot exceed their limits. Draw $s$ candidates uniformly without
replacement. Call a pair forbidden if a unit type marks both goods. There are $e\le U\binom r2$ forbidden pairs, and
$N(N-j)\ge rD(rD-j)\ge r(r-1)D^2$ for $j<s\le D$. By Lemma~\ref{lem:avoid} the draw contains no forbidden pair with probability at least the product
in~\eqref{eq:pair-test}. A given type with MMS $t$ has at least four marks in the draw with probability at most $\binom s4(\Lambda/D)^4$.
By~\eqref{eq:pair-test} some draw respects all limits.
\end{proof}

\subsection{Extending a cover}\label{sec:complete}

If no suitable pair exists with $r$ agents left, Lemma~\ref{lem:second} gives $r<n$ and $U$ blocks of size at most $r$ that
cover all pairs of $nt-c(n-r)$ points. We now show that $m=U+d$ blocks of size at most $n$ then cover all pairs of $nt$ points. The
two lemmas in this subsection concern only covers. The numbers $n\ge5$, $t$, $U$, $d$ and $c$ satisfy~\eqref{eq:range}
and~\eqref{eq:c}, and $r$ is an integer with $2\le r<n$. For $d=0$ we have $U=m$ and $c=2$.

\begin{lemma}[No additional blocks]\label{lem:single}
Let $d=0$. If $C\bigl(nt-2(n-r),r\bigr)\le m$, then $C(nt,n)\le m$.
\end{lemma}
\begin{proof}
Let $t\ge5$ and put $v_j=nt-2(n-j)$ for $r\le j\le n$. Then $v_j-5j=(t-2)n-3j\ge0$, and
Theorem~\ref{thm:grow} gives $C(v_{j+1},j+1)\le C(v_j,j)$ for $r\le j<n$. Hence
$C(nt,n)\le C(v_r,r)\le m$.

Now let $t\in\{3,4\}$. The number of points is $rt+(t-2)(n-r)>rt$, so every point lies in at
least $t+1$ blocks. Counting incidences gives
\[
 (t+1)\bigl(rt+(t-2)(n-r)\bigr)\le mr .
\]
For $t=3$ we have $m=12$, and the inequality reads $4(n-r)\le0$, which is impossible. For $t=4$
we have $m\in\{20,21\}$. The inequality is impossible for $m=20$. For $m=21$ it gives
$r\ge10(n-r)$, so $n\ge11$, and Lemma~\ref{lem:static} gives
$C(4n,n)\le21=m$.
\end{proof}

Let $d\ge1$, and suppose that $U$ blocks of size at most $r$ cover all pairs of $nt-c(n-r)$ points. We want to add $c$ disjoint
groups $G_1,\ldots,G_c$ of $n-r$ new points each,
for a total of $nt$ points. We add one whole group to each of the $U$ old blocks. The
enlarged blocks have size at most $r+(n-r)=n$. An old point $x$ \emph{misses} the
group $G_i$ if no block containing $x$ received $G_i$. The $d$ additional
blocks must cover all pairs of new points, and all pairs of an old point and a point of a group that it misses.

To state when this works, let $\lambda$ be the number of old points divided by $r$, and put $\xi=(n-r)/r$. The number of old points is $rt+(t-c)(n-r)$, so
\begin{equation}\label{eq:xi}
 \xi=\frac{\lambda-t}{t-c}>0 .
\end{equation}
Let $a$ be the smallest number of old blocks containing a point. A block through a point contains at most $r-1$ of the $\lambda r-1$ others. Since
$(\lambda r-1)/(r-1)\ge\lambda>t$, we have $a\ge\lambda$ and $a\ge t+1$. Counting
incidences gives $a\lambda r\le Ur$, that is, $a\lambda\le U$. In summary,
\begin{equation}\label{eq:admissible}
 t+1\le a\le\frac Ut,\qquad
 t<\lambda\le\min\Bigl\{a,\ \frac Ua\Bigr\}.
\end{equation}
Finally, put
\begin{equation}\label{eq:E}
 f(i)=(c-1)\Bigl(\frac{c-2}{c-1}\Bigr)^{a-i},\qquad
 E=\begin{cases}
 \lambda f(1)+(a-\lambda)\dfrac{1-f(1)}{a-2}, & c=3,\\[2ex]
 \lambda f(1)+(a-\lambda)\dfrac{c-1-f(1)}{a-1}, & c\ge4.
 \end{cases}
\end{equation}
In the following proof, $f$ bounds the expected number of groups that an old point misses. For $c\ge4$, $rE$ bounds the expected
number of pairs of an old point and a group that it misses. For $c=3$, $rE$ bounds the expected number of old points that miss some group.

\begin{lemma}[Additional blocks]\label{lem:complete}
Let $d\ge1$, and suppose that $U$ blocks of size at most $r$ cover all pairs of $nt-c(n-r)$ points. If the numbers $\xi$ and
$E$ defined by these blocks satisfy
\begin{equation}\label{eq:complete}
 \begin{cases}
 2\xi+E\le1, & c=3,\\
 3\xi\le1\ \text{ and }\ E\le d-3, & c=4,\\
 \xi\le1\ \text{ and }\ \binom c2+c-2+E\le d, & c\ge5,
 \end{cases}
\end{equation}
then $C(nt,n)\le U+d$.
\end{lemma}
\begin{proof}
\emph{Assigning the groups.} Choose an old point $x_0$ that lies in exactly $a$ blocks, and let
$S$ be the set of these blocks. Give $G_1$ to every block in $S$. Give each other block one of
$G_2,\ldots,G_c$, independently and uniformly at random. Every old point shares a
block with $x_0$, so no old point misses $G_1$.

For an old point $x$ let $i_x\ge1$ be the number of blocks in $S$ that contain $x$. Each block in $S$
has at most $r$ points, and there are $\lambda r$ old points, so
\begin{equation}\label{eq:incidence}
                       \sum_x(i_x-1)\le ar-\lambda r=(a-\lambda)r .
\end{equation}
At least $a-i_x$ blocks outside $S$ contain $x$. The expected number of groups that $x$ misses is therefore at most
$f(i_x)$. The function $f$ is convex.

Let $c\ge4$. On $[1,a]$ the function $f$ lies below the chord from $(1,f(1))$ to $(a,c-1)$. Summing the values of the chord at
$i_x$ and using~\eqref{eq:incidence}, the expected number of pairs of an old point and a group that it misses is at
most $rE$. Let $c=3$. Then $x$ misses some group with probability at most $\min\{1,f(i_x)\}$. This is at most
the value at $i_x$ of the line through $(1,f(1))$ and $(a-1,1)$, because $f$ is convex with $f(a-1)=1$ and the line
increases. By~\eqref{eq:incidence}, the expected number of
old points that miss some group is at most $rE$. In both cases we fix an assignment that does not exceed the expectation.

\emph{Additional blocks.} For $c=3$ one block contains the $3(n-r)$ new points and all old points
that miss some group, since $3(n-r)+rE=(n-r)+r(2\xi+E)\le n$ by~\eqref{eq:complete}.

For $c\ge4$ we first cover the pairs of new points. If $c=4$, one block contains all of them, since
$4(n-r)=(n-r)+3\xi r\le n$. If $c\ge5$, we use the $\binom c2$ unions of two groups, which have size $2(n-r)=(n-r)+\xi r\le n$.
Next, for each $i\ge2$, split the old points that miss $G_i$ into sets of size at
most $r$ and add $G_i$ to each set. Rounding up costs less than one block per
group, so this uses fewer than $c-1+E$ blocks. By~\eqref{eq:complete} the total number of additional blocks is less than
$d+1$, so it is at most $d$.

The old blocks and the additional blocks cover all pairs
of $nt$ points, and all have size at most $n$. Hence $C(nt,n)\le U+d$.
\end{proof}

\subsection{Conclusion}\label{sec:conclude}

\begin{lemma}[Constants]\label{lem:constants}
Assume~\eqref{eq:range}. Then \eqref{eq:order} holds. Let $d\ge1$. For $c=3$ and
$s\in\{4,5,6\}$ condition~\eqref{eq:pair-test} holds. For all other $s>c$
condition~\eqref{eq:delete-test} holds. Condition~\eqref{eq:complete} holds
for every integer $a$ and real $\lambda$ satisfying~\eqref{eq:admissible}.
\end{lemma}

Appendix~\ref{app:constants} proves the lemma. For $t\ge18$ the proof uses
short estimates. For $4\le t\le17$ there are finitely many pairs $(t,d)$, and
we check the inequalities in exact rational arithmetic.

\begin{proof}[Proof of Theorem~\ref{thm:cover}]
Lemma~\ref{lem:upper} with $v=V(m,n)$ gives the upper bound. We have already treated $n\le4$ and all cases
outside~\eqref{eq:range}. In the remaining case use the policy
with two inventories. Agents who need at least three goods receive them, by
Section~\ref{sec:large-bundles} and Lemma~\ref{lem:constants}. Suppose that no suitable pair exists with $r$ agents left. By
Lemma~\ref{lem:second}, $r<n$ and $U$ blocks of size at most $r$ cover all pairs of $nt-c(n-r)$ points. Then
$C(nt,n)\le m$ by Lemma~\ref{lem:single} if $d=0$, and by Lemmas~\ref{lem:complete} and~\ref{lem:constants} if $d\ge1$. This
contradicts~\eqref{eq:below}, so a suitable pair always exists. By Lemma~\ref{lem:second} the
policy guarantees $1/p$.
\end{proof}

\begin{proposition}[Running time]\label{prop:time}
Given $p=\lfloor V(k-1,n)/n\rfloor$, the guarantee $1/p$ is attained by a polynomial-time policy.
\end{proposition}
\begin{proof}
For $n=2$ this is part of \citet[Theorem~7.2]{zhou}. The basic policy runs in polynomial time by Appendix~\ref{sec:implement}. Consider the policy
with two inventories. If all shares are zero, give nothing before the last arrival.
Otherwise $n\le |G|$. We compute $U$, $d$ and $c$ by counting types and using~\eqref{eq:c}. We have
$\Lambda=\max\{j,U/(j+1)\}$ for $j=\lfloor\sqrt U\rfloor$. Pairs are found by testing all of them. If $s\ge3$ and either $s\le c$ or $d=0$, the greedy rule
in the proof of Lemma~\ref{lem:independent} finds the bundle. Otherwise, if $c=3$ and $4\le s\le6$, test all sets of $s$ candidates. In all other
cases~\eqref{eq:delete-test} bounds the expected excess, and the method of conditional expectations in Appendix~\ref{sec:implement} applies
with limit $c$ for the types with MMS $t$.
\end{proof}

We do not know how to compute $p$ in polynomial time. If the goal is only the smallest guarantee
over all $n$, the basic policy does not need it.

\section{How the guarantee depends on the number of agents}\label{sec:period}

We now fix the number of types and vary the number of agents. By
Theorem~\ref{thm:cover} this is a question about $V(m,n)$ with $m=k-1$ fixed.
Theorem~\ref{thm:all} determines the smallest guarantee $\alpha_k=1/\lfloor\nu_m\rfloor$. We first ask for which $n$ it occurs.

\subsection{Large numbers of agents}

\begin{theorem}[Large $n$]\label{thm:periodic}
Let $k\ge2$ and $m=k-1$.
\begin{enumerate}
\item[\textup{(a)}] If $\nu_m$ is not an integer, then $\alpha_{k,n}=\alpha_k$ for all
$n\ge m/(\nu_m-\lfloor\nu_m\rfloor)$.
\item[\textup{(b)}] If $\nu_m=t$ is an integer, then for all $n\ge\max\{m,2\}$
\[
 \alpha_{k,n}=\begin{cases}
  1/t & \text{if }V(m,n)=nt,\\
  1/(t-1) & \text{otherwise.}
 \end{cases}
\]
There is a finite set $\mathcal G_k$ of positive integers such that, for all sufficiently large
$n$, the first case holds if and only if some element of $\mathcal G_k$ divides $n$.
\end{enumerate}
In particular, the sequence $\alpha_{k,n}$ is eventually periodic in $n$.
\end{theorem}
\begin{proof}
By~\eqref{eq:linear}, $\nu_m-m/n<V(m,n)/n\le\nu_m$. In case~(a) both ends have integer
part $\lfloor\nu_m\rfloor$ for the stated $n$. In case~(b) the integer part of
$V(m,n)/n$ is at least $t-1$, and it is $t$ exactly if $V(m,n)=nt$. Theorem~\ref{thm:cover}
gives the values. For $t=1$ the second case does not occur, since $V(m,n)\ge n$.

It remains to describe the $n$ with $V(m,n)=nt$. For a family $\mathcal F$ of pairwise
intersecting nonempty subsets of $[m]$, let $\mathcal N_{\mathcal F}$ be the set of all
positive integers $n$ for which there are integers $z_F\ge0$ with
\[
 \sum_{F\in\mathcal F}z_F=nt\qquad\text{and}\qquad
 \sum_{F\in\mathcal F:\,j\in F}z_F\le n\quad(j\in[m]).
\]
Here $z_F$ is the number of points that lie exactly in the blocks in $F$. So
$V(m,n)=nt$ if and only if $n$ lies in one of these finitely many sets. Each
$\mathcal N_{\mathcal F}$ is closed under addition. If it is nonempty, it therefore contains
all sufficiently large multiples of its greatest common divisor, and
no other large integers. Let $\mathcal G_k$ be the set of these greatest common divisors. It is
nonempty since the maximum defining $\nu_m$ is attained.
\end{proof}

If $\nu_m\ge2$ is an integer, the sequence thus converges if and only if $1\in\mathcal G_k$.

\subsection{Covers with \texorpdfstring{$t(t+1)$}{t(t+1)} blocks}\label{sec:tight}

For $t\ge2$, the equality $V(m,n)=nt$ requires $m\ge t(t+1)$ by~\eqref{eq:degree}.
We now characterize when equality holds at $m=t(t+1)$ for $t\ge3$. An \emph{affine plane}
of order $t$ has $t^2$ points and $t+1$ parallel classes of $t$ lines each. Each class
partitions the points into lines of size $t$, and every two points lie on a unique line.
An \emph{almost projective plane} of order $t$ \citep{hhs} is a pair cover with $t(t+1)$ points and as
many blocks, in which every block has $t+1$ points and every point lies in $t+1$ blocks.

\begin{proposition}\label{prop:integer}
Let $t\ge3$ and $n\ge2$. All pairs of $nt$ points can be covered by $t(t+1)$ blocks of
size at most $n$ if and only if at least one of the following holds.
\begin{enumerate}
\item[\textup{(i)}] An affine plane of order $t$ exists and $t\mid n$.
\item[\textup{(ii)}] An almost projective plane of order $t$ exists and $t+1\mid n$.
\end{enumerate}
If an almost projective plane of order $t$ exists, then $t+1$ is a square for $t\equiv0,3\pmod4$, and
$t-1$ is a square for $t\equiv1,2\pmod4$.
\end{proposition}

Copying the points of the planes shows that~(i) and~(ii) are sufficient.
Appendix~\ref{app:planes} proves the converse and the last statement. The main input for the converse is the
classification of the fractional solutions by \citet[Lemma~4.9]{hhs}. See also
\citet[Theorem~6.1]{furedi}, who calls the duals of almost projective planes twisted projective planes. The classification
rests on a theorem of \citet[Corollary~1]{bmp}. If
one of the two kinds of planes exists and $n>10t^4$, he also expresses $V(t(t+1),n)$ through certain covers in
these planes \citep[equation~(6.2)]{furedi}. For $t\ge4$, a formally verified proof that $n$ must be
divisible by $t$ or $t+1$ is contained in the software package of \citet{gardiner}.

The last statement is known. \citet[p.~250]{furedi} mentions that $t+1$ or $t-1$ must be a square and refers to
\citet{lamken} for further conditions. The
precise form is part of a result of \citet[Proposition~1.2]{bjs}, who apply the theorem of \citet{bose} on symmetric divisible designs, see \citet[Theorem~4.12]{hhs}. We include a short proof because
the matrix is needed for~(ii) anyway. No almost projective plane of order greater than three
is known \citep[Section~4]{hhs}.

\begin{proposition}[Least eventual period]\label{prop:least}
Let $t\ge3$ be a prime power and $k=t(t+1)+1$. The least eventual period of
$\alpha_{k,n}$ as a function of $n$ is $12$ for $t=3$. For $t\ge4$ it is $t$,
except possibly if $t=8$ or $t-1$ is a square. In these cases it is $t$ or $t(t+1)$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:jump} and Proposition~\ref{prop:least}]
Eventual periodicity is part of Theorem~\ref{thm:periodic}. We first verify Table~\ref{tab:small}. Recall that $C(2n,n)=6$ for
$n\ge2$ and $C(3n,n)\le13$ for $n\ge3$ \citep[Theorem~1.31 and Remark~1.32]{gs}. By~\eqref{eq:degree},
$C(tn,n)\ge t(t+1)$ for every integer $t\ge2$. For $k=1$ the guarantee is one by Theorem~\ref{thm:all}.

\emph{At most 12 types.} For $1\le m\le5$ we have $V(m,n)<2n$ and $\alpha_{k,n}=1$. For
$6\le m\le11$ we have $2n\le V(m,n)<3n$ and $\alpha_{k,n}=1/2$ for every $n\ge2$.

\emph{13 types.} Here $2n\le V(12,n)<4n$. Affine planes of order three exist. The twelve
translates of $\{0,1,4,6\}$ modulo $12$ form an almost projective plane of order three \citep[Example~4.10]{hhs},
because the differences of its elements cover all nonzero residues. By
Proposition~\ref{prop:integer}, $V(12,n)\ge3n$ if and only if $3\mid n$ or $4\mid n$. This also follows from
\citet[Theorem~1.31(10)]{gs}.

\emph{14 to 20 types.} For $13\le m\le19$ we have $2n\le V(m,n)<4n$. If $n\ge3$, then $V(m,n)\ge3n$ since $C(3n,n)\le13$. For $n=2$ we
have $V(m,2)\ge6$ if and only if $m\ge C(6,2)=15$.

\emph{21 types.} We have $V(20,n)<5n$, and $V(20,n)\ge3n$ since
$C(3n,n)\le13$ for $n\ge3$ and $C(6,2)=15$. Affine planes of order four exist. An almost projective plane of order four does not,
since five is not a square. By Proposition~\ref{prop:integer}, $V(20,n)\ge4n$ if and only if
$4\mid n$.

\emph{Prime powers.} Let $t\ge3$ be a prime power and $m=t(t+1)$. Then $\nu_m=t$, since an affine plane of order $t$ exists
and $\nu_m\le t$ by~\eqref{eq:count}. If $t\mid n$, then
$V(m,n)=nt$ and $\alpha_{k,n}=1/t$. If $n\equiv1\pmod{t(t+1)}$ and $n\ge m$, neither $t$ nor
$t+1$ divides $n$. Proposition~\ref{prop:integer} and Theorem~\ref{thm:periodic}(b) give
$\alpha_{k,n}=1/(t-1)$. So the sequence does not converge.

\emph{The least period.} Suppose first that there is no almost projective plane of order $t$. Then for $n\ge m$ the guarantee is
$1/t$ if $t\mid n$ and $1/(t-1)$ otherwise. So $t$ is an eventual period. Every eventual period maps large multiples of $t$ to
multiples of $t$, so it is a multiple of~$t$.

Now suppose that such a plane exists. Then for $n\ge m$ the guarantee is $1/t$ if $t\mid n$ or $t+1\mid n$, and
$1/(t-1)$ otherwise. So $t(t+1)$ is an eventual period. Let $h$ be any eventual period. Take a large
multiple $n$ of $t$ that is not divisible by $t+1$. Then $n+(t+1)h$ is not divisible by $t+1$ either. Since the
guarantee at $n+(t+1)h$ is $1/t$, we must have $t\mid n+(t+1)h$. Hence $t\mid(t+1)h$ and $t\mid h$. In the same way, a large multiple $n$ of $t+1$ that is not
divisible by $t$ and the number $n+th$ show that $t+1\mid h$. So the least eventual period is $t(t+1)$. For $t=3$ it is $12$.

Finally, let $t\ge4$, and suppose that an almost projective plane of order $t$ exists. By Proposition~\ref{prop:integer}, $t-1$ is a square,
or $t+1=j^2$ for an integer $j$. In the second case $t=(j-1)(j+1)$ is a power of a prime, and so are both factors. Two powers of the same prime that differ
by two are $1$ and $3$ or $2$ and $4$. Hence $t=8$. In either case the least eventual period is at least $t$,
so the periods are unbounded as $t$ ranges over prime powers.
\end{proof}

\section{Beyond binary types}\label{sec:additive-two}

Does the covering number also determine the guarantee if goods can have different
values? An \emph{additive} type assigns a nonnegative value to every good and values a
bundle at the sum. For two agents and at least $29$ types, \citet{zhou} determines the guarantee. We state this result and
compare it with the covering formula. The answer depends on the
benchmark. MMS rounds the average $w/n$ down for binary types. A benchmark without
rounding is the \emph{truncated proportional share} (TPS) \citep{bef},
\[
 \mathrm{TPS}_u=\max\Bigl\{d\ge0:\sum_{g\in G}\min\{v_u(\{g\}),d\}\ge nd\Bigr\}.
\]
It is always at least the MMS. For a binary type with $w\ge n$ approved goods it equals $w/n$. Write
$\alpha^{\mathrm{add}}_{k,2}$ and $\alpha^{\mathrm{add,TPS}}_{k,2}$ for the
optimal guarantees with $k$ additive types and two agents, defined as in
Section~\ref{sec:model} with MMS and TPS as the benchmark.

\begin{theorem}[Two agents, additive types, {Zhou~[\citealp[Theorem~8.1]{zhou}]}]\label{thm:additive-two}
Let $k\ge29$ and let $q=V(k-1,2)$ be the largest integer with
$\binom q2\le k-1$. Put $p=\lfloor q/2\rfloor$ and $b=k-1-\binom q2$, and let
$\Delta=1/(q-b+1)$ if $q$ is odd and $b\ge p$, and $\Delta=0$ otherwise. Then
\[
 \alpha^{\mathrm{add,TPS}}_{k,2}=\frac2q,\qquad
 \alpha^{\mathrm{add}}_{k,2}=\frac1{p+\Delta}.
\]
\end{theorem}

We refer to \citet[Appendix~E]{zhou} for the policy. The upper bounds show how the additional
$\Delta$ arises. Take $q$ goods. One type values each at one, and for every pair of
goods there is a type that approves just this pair. The first type has TPS $q/2$ and MMS $p$. If it arrives first and
receives two goods, the type of this pair can follow. This gives the bounds $2/q$ and $1/p$. If
$q=2p+1$ is odd and $b\ge p$, we can use the remaining $b$ types to raise the MMS of the first
type above $p$. Add a good $z$, choose $b$ of the old goods, and let the $b$ types
approve the pairs of $z$ and a chosen good. The first type now values the
chosen goods at one, the other $q-b$ old goods at $1-\Delta$ and $z$ at $\Delta$. A part with $p$
chosen goods and $z$ has value $p+\Delta$, and the complement has value
$p+1-(q-b)\Delta=p+\Delta$. A bundle that contains no pair of another type has value at most
one, and the bound $1/(p+\Delta)$ follows.

So for two agents and $k\ge29$ pair covers still determine the exact TPS guarantee, namely
$2/V(k-1,2)$. For MMS, $q=V(k-1,2)$ alone does not determine the additive guarantee. For odd $q$ and $b\ge p$, the additive MMS guarantee
is $1/(p+\Delta)$, strictly below the binary guarantee $1/p$.

\section{Open questions}\label{sec:open}

\paragraph{Computing the guarantee.}
The policies in Section~\ref{sec:formula} need the integer $p=\lfloor V(k-1,n)/n\rfloor$ and are
efficient otherwise. Can $p$ be computed in time polynomial in $k$ and $n$? Is there a
polynomial-time policy that attains $1/p$ for the given $n$ without being given $p$? The policy of
Theorem~\ref{thm:all} avoids this question only for the smallest guarantee over all $n$.

\paragraph{Growth of covers.}
For which constants $c$ does the inequality in Theorem~\ref{thm:grow} hold whenever $v\ge cr$?
The theorem gives $c=5$, and the counterexamples following it rule out $c\le13/4$.

\paragraph{Additive types.}
What replaces the covering number for MMS with additive types and more than two agents?

\section*{Use of generative AI}
The author used OpenAI Codex workers (GPT-6.3 Astra) to develop proof arguments, search for
counterexamples, write exact check programs, and audit proofs. The author used Anthropic's
Claude to simplify proofs, to draft and revise the text, and to review the manuscript. The ancillary files
contain the programs for the computer-assisted parts of the proofs.

\begingroup
\raggedright

\endgroup

\appendix
\section{The packing lemma for few constraints}\label{app:packing}

This appendix proves Lemma~\ref{lem:packing} for $p=1$ and $p=2$, where there are at most $M(1)=5$ and $M(2)=12$
constraints. It also describes the procedure that finds safe sets for all $p$.

\subsection{At most five constraints}\label{sec:round}

Suppose there are $\ell$ constraints. Write $A_i$
for the candidates marked by constraint $i$ and $a_i$ for its capacity.
Consider the linear program
\[
 \max\sum_g x_g
 \qquad\text{subject to}\qquad
 0\le x_g\le1,\qquad \sum_{g\in A_i}x_g\le a_i
 \quad(1\le i\le\ell),
\]
where $g$ ranges over all $rb$ candidates. The constant solution
$x_g=1/r$ is feasible since $|A_i|\le ra_i$, and its value is $b$. Take an optimal vertex. It is determined by
tight constraints, and at most $\ell$ of them are not bounds on a single entry. So at most $\ell$ entries are strictly between zero and one.

The entries equal to one form a safe set. If $\ell>0$, the fractional entries sum to less than $\ell$, so
\begin{equation}\label{eq:round}
 \text{at least }b-\ell+1\text{ entries are equal to one.}
\end{equation}
With at most five constraints we can recover the entire shortfall by choosing among the fractional entries.

\begin{lemma}\label{lem:five}
In Lemma~\ref{lem:packing}, if there are at most five constraints, a safe
set of size $b$ exists.
\end{lemma}

\begin{proof}
If at least $b$ entries are one, take any $b$ of them. Otherwise retain
the ones, subtract their counts from the capacities, and let $d>0$ be
the number of goods still needed. On the $f\le5$ fractional entries,
the total weight $W$ satisfies $d\le W<f$, since the optimum is at
least $b$ and each fractional weight is less than one. A constraint's
support now consists of the fractional entries it marks. A nonempty
support has positive weight and hence residual capacity at least one.
Thus any entry works for $d=1$.

\paragraph{Two entries.}
Suppose $d=2$ and every pair is forbidden. Each pair must lie in the
support of a constraint of residual capacity one. Fix an entry of weight
$x>0$. The supports of residual capacity one containing this entry must
together contain all $f$ entries. If there were at most two such supports,
their union would have weight at most $2-x<2$, since both count the
fixed entry when there are two. This contradicts $W\ge2$. Thus each
entry belongs to at least three such supports. Summing their weights
with multiplicity gives at least $3W\ge6$, although at most five
supports of weight at most one occur.

\paragraph{All but one entry.}
Suppose $d=f-1$. If a proper support of size $j$ had residual capacity
at most $j-1$, then the other $f-j$ entries, each of weight less than
one, would give $W<(j-1)+(f-j)=f-1$. Thus a proper support allows
all its entries. A full support has residual capacity at least $W\ge d$.
Any $d$ entries therefore work.

\paragraph{Three of five entries.}
The only remaining possibility with $d<f\le5$ is $d=3$, $f=5$.
A support of residual capacity one has size at most two. Otherwise
three of its entries have weight at most one and the other two have
weight less than two in total. This contradicts $W\ge3$. In the same
way, a support of residual capacity two has size at most three.
Consequently each constraint can forbid a pair, forbid just one triple,
or impose no restriction on triples.

Let $j$ be the number of distinct forbidden pairs. Two disjoint forbidden pairs
would have total weight at most two and the fifth entry weight less
than one, again impossible. Each pair belongs to three triples. If
$j\le2$, at most $3j+(5-j)\le9$ of the ten triples are forbidden,
since at least $j$ constraints are needed for the pairs.

For $j\ge3$ the pairs form a star or a triangle. Indeed, take two
pairs sharing a vertex. Any pair missing that vertex must join their
other endpoints. If this third pair occurs, every pair meeting all
three belongs to that triangle. Otherwise all pairs contain the common
vertex. A star excludes at most the $\binom42=6$ triples through its
center. A triangle excludes its own triple and $3\cdot2$ triples
containing two triangle vertices and one outside vertex. At most
$5-j\le2$ further constraints can exclude one triple each. In both
cases at least one triple survives. Adding the selected entries to the
retained ones completes the set.
\end{proof}

For $p=1$ we have $s=b$. So this proves Lemma~\ref{lem:packing} for $p=1$.

\subsection{At most twelve constraints}\label{sec:twelve}

Let $p=2$ and $s\ge3$. There are at most twelve constraints, all capacities are one or at least three, and $b\ge D=2s-1$.

\paragraph{Three goods.} Only constraints of capacity one matter. Lemma~\ref{lem:independent} applies by~\eqref{eq:turan}.

\paragraph{Twelve or more goods.} By~\eqref{eq:round} there is a safe set of at least $b-11\ge2s-12\ge s$ goods.

\paragraph{Four goods, at most two constraints of capacity three.} Split the marked set of each constraint of capacity three into three sets of at most
$r$ candidates each. Together with the sets marked by the constraints of capacity one we have at most $10+2\cdot3=16$ sets. Since $D^2=49>3\cdot16$,
Lemma~\ref{lem:independent} gives four candidates with at most one in each of these sets. They contain at most three marks of each constraint of capacity three.

\paragraph{The remaining cases.} We draw $s+1$ candidates and delete one, as in Section~\ref{sec:delete}. Here we need a more accurate bound for the
expected excess of a constraint of capacity $a<s$. Let $X$ be the number of marked candidates in the draw, and let $Y$ be the corresponding number for
$s+1$ independent draws with replacement. Then $\mathbb E(X-a)_+\le\mathbb E(Y-a)_+$, since $(x-a)_+$ is convex
\citep[Theorem~4]{hoeffding}. The variable $Y$ is binomial with $s+1$ trials and success probability at most $ra/(rD)=a/D$. Hence
\begin{equation}\label{eq:convex}
 \mathbb E(X-a)_+\le e_{s,a}:=\sum_{j=a+1}^{s+1}(j-a)\binom{s+1}j\Bigl(\frac aD\Bigr)^j\Bigl(1-\frac aD\Bigr)^{s+1-j}.
\end{equation}

Let $s=4$, and suppose that at least three constraints have capacity three. Since $e_{4,1}<0.177$ and $e_{4,3}<0.126$, the expected
total excess is at most $9e_{4,1}+3e_{4,3}<1.971<2$.

Let $5\le s\le11$. The expected total excess is at most $12e_s$, where $e_s$ is the maximum of $e_{s,a}$ over $a=1$ and $3\le a<s$. The maximum is
attained at $a=1$, where $e_{s,1}=\frac{s+1}D-1+\bigl(1-\frac1D\bigr)^{s+1}$. The values, rounded up, are
\[
\begin{array}{c|rrrrrrr}
s&5&6&7&8&9&10&11\\ \hline
12e_s&1.920&1.795&1.710&1.650&1.604&1.568&1.540
\end{array}
\]
The file \texttt{anc/check\_packing.py} compares the $44$ numbers $e_{s,a}$ exactly. This completes the proof of Lemma~\ref{lem:packing}.\qed

\subsection{Finding a safe set}\label{sec:implement}

The basic policy uses the following procedure. It gets the candidates, the marks and the capacities, and it returns a safe set of at most $b$ goods.

\paragraph{At most twelve constraints.}
Process the candidates one at a time. For each vector of mark counts within
the capacities, store a largest subset of the processed candidates with those
counts. Initially the only entry is the empty set at the zero vector.
For each candidate, try omitting it and including it in each stored set.
Discard vectors exceeding a capacity and keep a largest set for each resulting
vector. This suffices because future choices depend only on the counts.
There are at most $(|G|+1)^{12}$ vectors. Return a largest stored set,
truncated to $b$ goods if necessary. Deletion preserves safety, so this
attains the largest feasible cardinality subject to the cap.

\paragraph{More than twelve constraints.}
Return a largest set among those found by the following three rules.
\begin{itemize}
\item \emph{Pairs.} Test all subsets of at most $\min\{2,b\}$ candidates
and retain a largest safe one.
\item \emph{Greedy rule.} Join two candidates by an edge if a constraint of capacity one marks both. Choose a vertex of minimum degree, delete it and its
neighbors, and repeat. Take the longest safe initial segment of at most $b$ chosen candidates.
\item \emph{One deletion.} For each $s$ with $5\le s\le b$, ignore constraints
of capacity at least $s$ for this trial. They hold for every final set of size $s$.
Choose $s+1$ candidates one at a time. For each possible next candidate compute the
expected total excess if the remaining ones are drawn uniformly, and choose a candidate for which it is smallest. If the total excess is at most one at the end, delete one good as in
Section~\ref{sec:delete}.
\end{itemize}

The average of the conditional expectations over the next candidate is the current expectation, so the expectation never increases
\citep{raghavan}. If it is initially below two, the final excess is an integer below two. Suppose that $R'$ candidates are
left, $h'$ of them are still to be drawn, and a constraint of capacity $a$ has $y$ marks among the chosen candidates and $K'$ marks among the remaining ones.
Its expected excess is
\[
 \sum_{j=0}^{h'}(y+j-a)_+
 \frac{\binom{K'}{j}\binom{R'-K'}{h'-j}}{\binom{R'}{h'}} .
\]
All constraints have the same denominator $\binom{R'}{h'}\le 2^{|G|}$.
The total excess is at most $k|G|$, so the numerator of the sum is at
most $k|G|2^{|G|}$. Thus each comparison takes polynomially many bit
operations. There are at most $b$ choices of $s$ and at most $|G|$
steps per draw, each testing at most $|G|$ candidates.

\paragraph{The procedure succeeds.} Suppose that Lemma~\ref{lem:packing} provides a safe set of size $s=\lceil b/p\rceil$. We claim that the procedure returns a set of at least this
size. This is clear for at most twelve constraints. If there are more, then $p\ge3$. For $s\le2$ we test all sets. For $s\in\{3,4\}$, and for $p=3$ and $s=5$ if all
capacities below five are one, the proof uses the greedy rule of Lemma~\ref{lem:independent}, whose first $s$ candidates form a safe set. In all other cases the
expected excess is initially below two.

\section{Proof of the growth theorem}\label{app:growth}

This appendix proves Theorem~\ref{thm:grow}. Fix integers $r\ge2$ and
$v\ge5r-3$ and put $m=C(v,r)$. It is convenient to pass to the dual
hypergraph. Record each point of a cover by the set of blocks that contain it.
A cover of $v$ points by $m$ blocks of size at most $r$ then becomes a multiset
of $v$ nonempty subsets of $[m]$ such that any two of them intersect and each
$i\in[m]$ lies in at most $r$ of them \citep[Proposition~3.2]{furedi}. We call
such a multiset an \emph{intersecting multihypergraph} with $v$ \emph{edges}
and maximum \emph{degree} at most $r$. The elements of $[m]$ are its
\emph{vertices}. Edges are counted with multiplicity, and we speak of copies of an edge.

We have to find an intersecting multihypergraph on $[m]$ with $v+2$ edges and
maximum degree at most $r+1$. We call it an \emph{enlargement}. Each step below
replaces one copy of an edge by three edges such that every degree
increases by at most one. \emph{Suppose, for a contradiction, that no enlargement exists.} Among
all intersecting multihypergraphs on $[m]$ with $v$ edges and maximum degree at
most $r$, choose $\mathcal H$ with the smallest sum of edge sizes and, subject to
that, with the fewest distinct edges.

Our goal is to color the vertices with three colors so that every edge contains
all three. Each color class would then meet every old edge. Removing one edge
would let us use three of its vertices to make the color classes meet pairwise
without increasing any degree by more than one. To find such a coloring, we show
that distinct edges meet in single vertices and that different pairs of distinct
edges have different intersection vertices.

\begin{lemma}[Properties of $\mathcal H$]\label{lem:minimal}
\begin{enumerate}
\item[\textup{(a)}] Every edge has at least six vertices.
\item[\textup{(b)}] No edge properly contains another.
\item[\textup{(c)}] For every edge $S$ and $i\in S$ there is an edge $F$ with
$F\cap S=\{i\}$.
\item[\textup{(d)}] Let $A\ne B$ and $C\ne D$ be edges with
$\{A,B\}\cap\{C,D\}=\varnothing$. Then
$\mathbf 1_A+\mathbf 1_B\ne\mathbf 1_C+\mathbf 1_D$, where $\mathbf 1$ denotes
the incidence vector.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) An edge $S$ meets each of the $v-1$ others, and a vertex of $S$ lies in at
most $r-1$ of these. Hence $|S|(r-1)\ge v-1\ge5r-4=5(r-1)+1$.

(b) If $S\subsetneq T$, replace a copy of $T$ by $S$. Every edge meets $S$, so
the multihypergraph remains intersecting. The sum of edge sizes decreases.

(c) Otherwise $S\setminus\{i\}$ meets every edge other than $S$, and it
meets $S$ by~(a). Replacing one copy of $S$ by $S\setminus\{i\}$ decreases
the sum of edge sizes.

(d) If the sums were equal, we could replace one copy each of $A$ and $B$ by
one copy each of $C$ and $D$. This changes neither the degrees nor the sum of
edge sizes. Repeating it until $A$ or $B$ disappears reduces the number of
distinct edges.
\end{proof}

For edges $D,E$ that contain a vertex $z$, write $D\sim_zE$ if $|D\cap E|\ge2$,
that is, if they share a vertex other than $z$. By~(a) this relation is
reflexive, and it is clearly symmetric.

\begin{lemma}[Transitivity]\label{lem:transitive}
For every vertex $z$, the relation $\sim_z$ is transitive.
\end{lemma}
\begin{proof}
Otherwise there are edges $B,C,L$ containing $z$ with
\begin{equation}\label{eq:triple}
            B\cap C=\{z\},\qquad L\sim_zB,\qquad L\sim_zC .
\end{equation}
Among all such triples and all $z$, choose one with $|B|+|C|$ smallest.
Replace one copy of $L$ by the three sets
\[
     B,\qquad C,\qquad L'=(L\setminus\{z\})\cup\bigl([m]\setminus(B\cup C)\bigr).
\]
The degree of $z$ increases by one. The other vertices of $B\cup C$ gain one
from $B$ or $C$, and the remaining vertices gain at most one from $L'$. The new
sets $B$ and $C$ meet in $z$, and both meet $L'$ by~\eqref{eq:triple}. Every
other edge meets $B$ and $C$. Since this is not an enlargement, some edge
$Z$ misses $L'$. Then $Z\subseteq B\cup C$, and $Z\cap L=\{z\}$ since $Z$
meets $L$. By~\eqref{eq:triple}, $Z$ differs from $B$ and $C$. By
Lemma~\ref{lem:minimal}(b) it is contained in neither, so $Z\sim_zB$ and
$Z\sim_zC$.

The triple $B,C,Z$ thus satisfies~\eqref{eq:triple} with $Z$ in place of $L$,
and $|B|+|C|$ is unchanged. The same argument gives an edge $Z'$ with
\[
 Z'\subseteq B\cup C,\qquad Z'\cap Z=\{z\},\qquad
 Z'\sim_zB,\qquad Z'\sim_zC .
\]
Now $Z,Z'$ and $B$ also form a triple as in~\eqref{eq:triple}. By the choice of
$B$ and $C$, we have $|Z|+|Z'|\ge|B|+|C|$. On the other hand,
$Z\setminus\{z\}$ and $Z'\setminus\{z\}$ are disjoint subsets of
$(B\cup C)\setminus\{z\}$, which has $|B|+|C|-2$ elements. They therefore
partition it, and $\mathbf 1_Z+\mathbf 1_{Z'}=\mathbf 1_B+\mathbf 1_C$. Each of
$Z,Z'$ shares a vertex other than $z$ with both $B$ and $C$, so neither equals $B$ or $C$. This
contradicts Lemma~\ref{lem:minimal}(d).
\end{proof}

\begin{lemma}\label{lem:linear}
Any two distinct edges share exactly one vertex.
\end{lemma}
\begin{proof}
Suppose not. Among all pairs of distinct edges that share at least two
vertices, choose $S,T$ with $R=S\cap T$ smallest. Fix $q_0\in R$ and
put $F=[m]\setminus(S\cup T)$.

Let $E$ be an edge that meets $T$ in a single vertex $q\in R$. Since
$S\sim_qT$, transitivity shows that $E\cap S=\{q\}$ as well. Thus
$E\setminus\{q\}\subseteq F$. Let $\mathcal A$ be the family of all sets
$E\setminus\{q_0\}$ for edges $E$ with $E\cap T=\{q_0\}$. Let $\mathcal B$ be the
family of all sets $E\setminus\{q\}$ for edges $E$ with $E\cap T=\{q\}$ and
$q\in R\setminus\{q_0\}$. Every member of $\mathcal A$ meets every member of
$\mathcal B$, since the corresponding edges intersect and can do so only in
$F$.

For $H\subseteq F$, consider replacing one copy of $T$ by
\[
 S,\qquad T_1=\{q_0\}\cup(T\setminus S)\cup(F\setminus H),\qquad
 T_2=(T\setminus\{q_0\})\cup H .
\]
We split $F$ between $T_1$ and $T_2$. An edge meeting $T$ only at $q_0$ needs a
vertex of $H$ to meet $T_2$. An edge meeting $T$ only at another vertex of $R$
needs a vertex of $F\setminus H$ to meet $T_1$. We claim that
\begin{equation}\label{eq:hit}
 \text{if $H$ meets every member of $\mathcal A$, then $H$ contains a member of $\mathcal B$.}
\end{equation}
Suppose $H$ meets every member of $\mathcal A$.
Every degree increases by exactly one. The three sets meet pairwise, in $q_0$, in
$R\setminus\{q_0\}$ and in $T\setminus S\ne\varnothing$. Every edge meets
$S$. An edge $E$ that misses $T_2$ satisfies $E\cap T=\{q_0\}$, and
$E\setminus\{q_0\}\in\mathcal A$ misses $H$, contrary to the assumption on $H$.
Since there is no enlargement, some edge $E$ misses $T_1$. Then $E\cap T$ is
a nonempty subset of $R\setminus\{q_0\}$. By the choice of $S$ and $T$ it is a
single vertex $q$. Hence $E\setminus\{q\}\in\mathcal B$, and this set is
contained in $H$ because $E$ misses $F\setminus H$.

By Lemma~\ref{lem:minimal}(b) and~(c) there is an edge $Q$ that meets $S$ only
in a vertex of $S\setminus T$. Put $J=Q\cap F$. The edges defining $\mathcal A$
and $\mathcal B$ meet $S\cup T$ only in $R$, and $Q$ misses $R$. So $J$ meets every member of
$\mathcal A$ and of $\mathcal B$. By~\eqref{eq:hit}, $J$ contains a member of
$\mathcal B$. Choose such a member $B_0$ minimal under inclusion, say
$B_0=E_0\setminus\{q\}$ for an edge $E_0$. The set $F\setminus J$ contains no
member of $\mathcal B$, since $J$ meets all of them. By~\eqref{eq:hit} it misses
some $A_0\in\mathcal A$, and so $A_0\subseteq J$.

Pick $z\in A_0\cap B_0$. By minimality $B_0\setminus\{z\}$ contains no member of
$\mathcal B$. By~\eqref{eq:hit} some $A_1\in\mathcal A$ misses it. Since $A_1$
meets $B_0$, we have $A_1\cap B_0=\{z\}$. The vertex $z$ lies in the four edges in
\[
 \{q_0\}\cup A_1\ \sim_z\ \{q_0\}\cup A_0\ \sim_z\ Q\ \sim_z\ \{q\}\cup B_0=E_0 .
\]
The first relation holds because of $q_0$. The others hold because $A_0$ and $B_0$
are contained in $Q$ and have at least five elements. By transitivity the first
and the last edge share a vertex other than $z$. But $q\ne q_0$ and
$A_1\cap B_0=\{z\}$, so they do not.
\end{proof}

\begin{lemma}\label{lem:degree-two}
No vertex lies in three distinct edges.
\end{lemma}
\begin{proof}
Suppose $\beta$ lies in the distinct edges $S,Q,Q'$. Since $v>r$, some edge
$W$ avoids $\beta$. It meets $S,Q,Q'$ in single vertices $x,y,y'$, respectively.
These are distinct by Lemma~\ref{lem:linear}, since the three edges already
share $\beta$. By Lemma~\ref{lem:minimal}(a) we can pick
\[
 a\in S\setminus\{x,\beta\},\qquad c\in W\setminus\{x,y,y'\},\qquad
 \text{and put}\quad F=[m]\setminus(S\cup W).
\]
We want to replace $a$ in $S$ by $Q\cap F$. An edge that meets $S$ only at $a$
can miss this replacement only if it meets $Q$ at $y$.
By Lemma~\ref{lem:linear}, at most one distinct edge contains both $a$ and $y$. If there is such an edge $D$, it
differs from $S,W,Q,Q'$, so it has at least four vertices in $F$. At most one
of them lies in $Q'$. In this case let $G$ consist of one vertex of
$(D\cap F)\setminus Q'$. If there is no such edge, let $G=\varnothing$.

Replace one copy of $S$ by the three sets
\begin{align*}
 X&=(S\setminus\{a\})\cup(Q\cap F)\cup G,\\
 Y&=(W\setminus\{c\})\cup\{a\}\cup\bigl(F\setminus(Q\cup Q'\cup G)\bigr),\\
 Z&=(S\setminus\{x\})\cup\{c\}\cup(Q'\cap F).
\end{align*}
The sets $Q\cap F$ and $Q'\cap F$ are disjoint. Going through $S$, $W$ and $F$ shows that
every degree increases by exactly one. Moreover, $x\in X\cap Y$,
$\beta\in X\cap Z$ and $a\in Y\cap Z$. We show that every edge $E$ meets
$X$, $Y$ and $Z$. This gives an enlargement, a contradiction.

\emph{The set $X$.} We may assume $E\cap S=\{a\}$. Then $E\ne Q$, and $E$ meets
$Q$ outside $S$. If they meet in $F$, then $E$ meets $X$. Otherwise they
meet in $y$, so $E=D$ meets $G$.

\emph{The set $Y$.} We may assume $E\cap W=\{c\}$ and $a\notin E$. Then $E$ is
none of $S,W,Q,Q'$, so it has at least four vertices in $F$. At most three
of them lie in $Q\cup Q'\cup G$.

\emph{The set $Z$.} We may assume $E\cap S=\{x\}$. If $E=W$, then $E$ contains
$c$. Otherwise $E\cap W=\{x\}$ and $E\ne Q'$, so $E$ meets $Q'$ in $F$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grow}]
By Lemmas~\ref{lem:linear} and~\ref{lem:degree-two}, any two distinct edges of
$\mathcal H$ share exactly one vertex, and different pairs of edges share
different vertices. Fix an edge. By Lemma~\ref{lem:minimal}(a) and~(c) it meets at
least six others in distinct vertices, so there are at least four
distinct edges $E_1,\ldots,E_g$.

We color $[m]$ with three colors such that every edge contains all three
colors. Identify the common vertex of $E_i$ and $E_j$ with the pair $ij$. Color the
six pairs from $\{1,2,3,4\}$ by the three perfect matchings. For each
$i\ge5$ give the pairs $i1,i2,i3$ different colors. Color all other
vertices arbitrarily.

Remove one copy of an edge $S$. For $j=1,2,3$ let $N_j$ be the set of all vertices
of color $j$, and pick a vertex $x_j\in S$ of color $j$. Add the three sets
$N_1\cup\{x_3\}$, $N_2\cup\{x_1\}$ and $N_3\cup\{x_2\}$. They meet pairwise in
$x_1,x_2,x_3$. Every edge meets each of them since it contains all colors. A vertex
outside $S$ gains one. A vertex in $S$ gains at most $2-1=1$. We have
constructed an enlargement, a contradiction. The dual of an enlargement
is a cover of $v+2$ points by $C(v,r)$ blocks of size at most $r+1$.
\end{proof}

\section{Upper bounds on covering numbers}\label{app:static}

This appendix proves Lemma~\ref{lem:static}. Let $B_t=t\lfloor3t/2\rfloor$. We have to
cover $nt$ points by at most $B_t$ blocks if $t=5$ or $t\ge7$, and by at most $6$,
$13$, $22$ and $49$ blocks if $t=2,3,4,6$, respectively. Two remarks are used
throughout. A cover of $w$ points can be restricted to fewer points. Replacing
every point of a cover by $h$ copies multiplies the block size by $h$ and also
covers the pairs of copies. In particular,
\begin{equation}\label{eq:copies}
  C(nt,n)\le C(w,g)\qquad\text{if}\quad
  h=\lfloor n/g\rfloor\ge1,\quad w=\lceil nt/h\rceil .
\end{equation}
We call~\eqref{eq:copies} \emph{copying from block size $g$}.

\paragraph{Known covering numbers.}
Put $L(v,g)=\lceil\frac vg\lceil\frac{v-1}{g-1}\rceil\rceil$. We use the
following results in the form given by \citet{gs}. We have $C(3t,3)=L(3t,3)=B_t$
(Theorem~1.24, due to \citet{fort}) and $C(v,4)=L(v,4)$ for $v\notin\{7,9,10,19\}$
(Theorem~1.25, due to \citet{millsquad,millsquadtwo}). We have $C(v,5)\le L(v,5)+1$ except possibly for $v=15$, for
$v\equiv0\pmod4$ with $v\le280$, for $v\equiv9\pmod{20}$ with $v\le429$, for
$v\equiv17\pmod{20}$ with $v\le377$, and for $v\in\{13,53,73\}$
(Theorem~1.28).

\paragraph{Projective planes.}
Let $q$ be a prime power. The projective plane of order $q$ has $q^2+q+1$
points and as many lines, all lines have $q+1$ points, and every two points lie
on a line. Remove the points of one line. The other $q^2$ points still have all
pairs covered, and no line contains more than $q$ of them. Write $n=hq+b$
with $0\le b<q$. Combining $h$ copies of these $q^2$ points with
$\min\{h,b\}$ copies of the points on the removed line gives
\begin{equation}\label{eq:plane-count}
  hq^2+\min\{h,b\}(q+1)
\end{equation}
points covered by $q^2+q+1$ blocks of size at most $n$. If $b\le h$, this is at least $nq$. The condition holds whenever $n\ge q(q-1)$.

\paragraph{Small values of $t$.}
Theorem~1.31 and Remark~1.32 of \citet{gs} give $C(2n,n)=6$ and $C(3n,n)\le13$ for $n\ge5$.
For $t=4$ use~\eqref{eq:plane-count} with $q=4$. It gives $C(4n,n)\le21$
except for $n=6,7,11$. Table~1.33 of \citet{gs} gives $C(24,6)\le22$ and
$C(28,7)\le22$, and an explicit cover from \citet{ljcr} gives
$C(44,11)\le21$. The script \texttt{anc/check\_static.py} contains explicit covers for these three bounds.

Let $t=6$. The block-size-four formula gives $C(24,4)=48$.
Since $30$ is outside the exceptions for block size five, we have
$C(30,5)\le L(30,5)+1=49$. This is enough because $M_6+1=49$.
Explicit covers from \citet{ljcr} show that $C(6n,n)$ is at most
$47,46,46,48,46$ for $n=6,7,9,11,13$. By copying, these seven bounds settle all
$5\le n\le16$. For $17\le n\le24$ the script
contains covers of $6n$ points by $49$ blocks of size at most $n$. In the
language of Appendix~\ref{app:growth}, each of them is an intersecting
multihypergraph on $\mathbb Z_{49}$ that contains all $49$ translates of
the difference cover $\{0,1,2,5,24,33,36,44\}$, a set whose differences represent every residue \citep{colbourn}. Adding further copies of $48$ of these translates adds
$48=6\cdot8$ edges and increases every degree by at most eight. This gives $C(6n,n)\le49$ for all $n\ge17$.

For the rest of the proof let $t=5$ or $t\ge7$.

\paragraph{Large $t$.}
Let $t\ge78$. If $3\mid n$, copying from block size three gives $B_t$ blocks.
Copying from block size four works if $n/\lfloor n/4\rfloor\le4.2$. Then
$w\le4.2t+1$ and
\[
 C(w,4)\le\frac{w(w+1)}{12}+1\le\frac{(4.2t+1)(4.2t+2)}{12}+1
        \le\frac{t(3t-1)}2\le B_t .
\]
Copying from block size five works if $n/\lfloor n/5\rfloor\le5.4$. Let $v$ be
the least integer with $v\ge w$ and $v\equiv2\pmod4$. Then
$v\le5.4t+4$, none of the exceptions applies to $v$, and
\[
 C(v,5)\le\frac{v(v+2)}{20}+2\le\frac{(5.4t+4)(5.4t+6)}{20}+2
        \le\frac{t(3t-1)}2\le B_t .
\]
The last condition holds for all $n\ge55$. For $n<55$ the only values not covered
by one of the three cases are $7,11,13,14,17,19,22,23,34$ and $38$. Halving the even ones
reduces them to
\[
                    g\in\{7,11,13,17,19,23\} .
\]

For such $g$ let $Q\ge t$ be an integer without prime factors less than
$g$. Take $g$ groups of $t$ points, and let the points of group $i$ be
$(i,x)$ with $0\le x<t$, for $0\le i<g$. For every pair $(a,b)\in\mathbb Z_Q^2$
take the block of all points $(i,x)$ with $x\equiv a+ib\pmod Q$. Two points in
different groups $i,j$ determine $b$ and then $a$, since $i-j$ is invertible
modulo $Q$. Hence these $Q^2$ blocks of size at most $g$ cover all pairs from
different groups. Split each group into $\lceil t/\lfloor g/2\rfloor\rceil$ parts of
size at most $\lfloor g/2\rfloor$ and take all unions of two parts. In total
this gives
\begin{equation}\label{eq:groups}
 C(gt,g)\le Q^2+g\binom{\lceil t/\lfloor g/2\rfloor\rceil}2 .
\end{equation}
For $78\le t<500$ and the six values of $g$ the script checks that the right side is at most $B_t$ for the
least such $Q$. These are $2{,}532$ comparisons. Let $t\ge500$. If $g=7$, there is a suitable $Q\le t+5$, since the
residues $1,7,11,13,17,19,23,29$ modulo $30$ leave no larger gaps. If
$g>7$, consider the $60$ integers from $t$ to $t+59$. Among them $16$ are coprime
to $30$. At most $\sum_{q\in\{7,11,13,17,19\}}\lceil60/(2q)\rceil=15$ are odd
multiples of one of the primes $7,11,13,17,19$. Hence there is a suitable
$Q\le t+59$. In both cases the right side of~\eqref{eq:groups} is at most
\[
 Q^2+\frac g2\Bigl(\frac t{\lfloor g/2\rfloor}+1\Bigr)^2
 <1.49\,t^2\le B_t .
\]
To verify the strict inequality, replace $Q$ by $t+5$ for $g=7$ and by $t+59$ otherwise.
After division by $t^2$, this upper bound decreases with $t$, so it suffices to check $t=500$.

\paragraph{Small $t$ and large $n$.}
Let $t<78$ and $n\ge180$. For $t\in\{5,7,8,9\}$ use the projective plane of order
$t$, which has $t^2+t+1\le B_t$ lines and satisfies $n\ge t(t-1)$. For
$t\ge10$ copy from block size four. Since $\lfloor n/4\rfloor\ge45$, we have
$n/\lfloor n/4\rfloor\le4+1/15$. The resulting bound
$L(\lceil61t/15\rceil,4)\le B_t$ is checked for the $68$ values $10\le t<78$.

\paragraph{A finite list.}
There remain the $12{,}600$ pairs $(t,n)$ with $5\le t<78$, $t\ne6$, and
$5\le n<180$. For each of them the script finds one of the following
constructions with at most $B_t$ blocks. The first are copying from block size
three, four or five, and~\eqref{eq:plane-count}. At $(t,n)=(7,41)$, five copies of
the projective plane of order seven give $285$ points and block size $40$.
Theorem~\ref{thm:grow} adds the two missing points. The
last construction generalizes~\eqref{eq:groups}. Copy from a block size $g$ with
$6\le g\le30$. Let $q\ge5$ be a prime power, and take $g$ groups of
$z=\min\{q,\lceil w/g\rceil\}$ points. Assign to the groups the
$q+1$ indices in $\mathbb F_q\cup\{\infty\}$ as evenly as possible. For each
$(a,b)\in\mathbb F_q^2$ take the block that contains from each group the point with label
$a+ib$ if the index is $i$, and with label $b$ if the index is $\infty$, whenever this
point exists. These $q^2$ blocks cover all pairs of points with different indices.
Cover the points with the same index separately, using one block if there are at most $g$
of them and all unions of two parts of size at most $\lfloor g/2\rfloor$ otherwise.
For $g=7$ we may instead restrict one of the covers of $10,13,17,19,21,35$ points
by $3,6,9,11,13,32$ blocks. The first five numbers are in Table~1.33 of \citet{gs}, and the
last cover is from \citet{ljcr}. The script contains all six covers. If $w>gz$, cover the $w-gz$ additional points in the same way. Take also
all unions of a part of at most $\lfloor g/2\rfloor$ additional points and
a part of at most $\lceil g/2\rceil$ old points.

To count the blocks, let $u_i$ be the number of points assigned index $i$ and
$e=\max\{0,w-gz\}$ the number of additional points. Write $H_g(u)$ for the number
of blocks used to cover $u$ points within one index or among the additional points,
with $H_g(0)=0$. The construction uses at most
\[
 q^2+\sum_i H_g(u_i)+H_g(e)
 +\left\lceil\frac{e}{\lfloor g/2\rfloor}\right\rceil
  \left\lceil\frac{gz}{\lceil g/2\rceil}\right\rceil
\]
blocks. The last term counts the blocks joining additional points to old points.

The script checks every pair of points in all explicit covers and evaluates all
counts in integer arithmetic. The formulas for blocks of size three, four and five and the bounds for $t\le3$ are taken from the literature. This completes the proof of
Lemma~\ref{lem:static}.

\section{The constants in the policy with two inventories}\label{app:constants}

This appendix proves Lemma~\ref{lem:constants}. We assume~\eqref{eq:range}. Recall that $p=t-1$, $D=(s-1)p+1$ and
$\Lambda=\max\{j,U/(j+1)\}$ with $j=\lfloor\sqrt U\rfloor$. Since $U\ge t^2$, we have $\Lambda\ge t$. For $d=0$ we have $c=2<t$. So let $d\ge1$, which
requires $t\ge4$.

For fixed $t$ and $d$ all conditions become weaker if $U$ decreases. Indeed, $\Lambda$ does not increase, and the range in~\eqref{eq:admissible} becomes
smaller. We may therefore assume
\[
                                   U=M_t-d .
\]

\subsection{Finitely many cases}

Let $4\le t\le17$. There are $679$ pairs $(t,d)$. For each of them the file
\texttt{anc/check\_formula.py} verifies the claims in exact rational
arithmetic. We explain why finitely many comparisons suffice.

\paragraph{All $s\ge13$ at once.}
The number $\beta$ in~\eqref{eq:delete-test} decreases with $s$, because $s/D$ and
$(s+1)/D$ do. The $c+1$ factors of $(s+1)s\cdots(s-c+1)$ have mean $s+1-c/2$. By
the inequality of arithmetic and geometric means,
\begin{equation}\label{eq:tail}
 \beta'\le\frac1{(c+1)!}\Bigl(\Lambda\,\frac{s+1-c/2}{(s-1)p+1}\Bigr)^{c+1}.
\end{equation}
The ratio $(s+1-c/2)/((s-1)p+1)$ is monotone in $s$ and tends to $1/p$. For
$s\ge13$ it is at most the maximum of $1/p$ and its value at $s=13$. It thus
suffices to check~\eqref{eq:delete-test} once, with $\beta$ at $s=13$ and this
upper bound for $\beta'$. The values $c<s\le12$ are checked individually, with
condition~\eqref{eq:pair-test} for $c=3$, $s\le6$ and
condition~\eqref{eq:delete-test} otherwise.

\paragraph{All real $\lambda$ at once.}
For fixed $a$, the quantities $\xi$ and $E$ are affine in $\lambda$. If the
inequalities~\eqref{eq:complete} hold at $\lambda=t$ and at the upper end of the range
in~\eqref{eq:admissible}, they hold in between. There are finitely many
integers $a$, and for each of them the script checks both ends. All comparisons hold.

\subsection{All large \texorpdfstring{$t$}{t}}

Let $t\ge18$. Since $M_t<3t^2/2$ and $d\ge1$, we have $U<3t^2/2$ and
\begin{equation}\label{eq:large-bounds}
 t\le\Lambda\le\sqrt U<\frac{49}{40}t,\qquad
 \frac\Lambda p<\frac{49\cdot18}{40\cdot17}<\frac{13}{10},\qquad
 \frac{U+d}{p^2}<\frac32\Bigl(\frac{18}{17}\Bigr)^2=\frac{486}{289}=:\rho .
\end{equation}
Moreover, $d\le M_t-t(t+1)<t^2/2$. If $c\ge6$, then $c\le\sqrt{d/2}$, that is,
\begin{equation}\label{eq:c-large}
                               2c^2\le d<\frac{t^2}2 ,
\end{equation}
and thus $c<t/2$. For $c\le5$ this is clear. In particular $c<t\le\Lambda$, which proves~\eqref{eq:order}.

\paragraph{Bundles with $c=3$.}
Let $s\in\{4,5,6\}$. We have $U/D^2<\rho/(s-1)^2$,
$\Lambda/D<\frac{13}{10(s-1)}$ and $d\le4$. The first condition
in~\eqref{eq:pair-test} holds since $\rho<3$. The left side of the second is
greater than $0.22$, $0.28$ and $0.31$ for $s=4,5,6$, respectively. The right side is less
than $0.15$, $0.23$ and $0.28$.

Let $s\ge7$. Then $(U+d)\beta<\rho\,\frac{s(s+1)}{2(s-1)^2}\le\frac{28}{36}\rho$, and
\eqref{eq:tail} gives
\[
 (U+d)\beta+d\beta'<\frac{28}{36}\rho
   +\frac4{4!}\Bigl(\frac{13}{10}\cdot\frac{13}{12}\Bigr)^4<2 ,
\]
since $(s-\frac12)/(s-1)\le13/12$.

\paragraph{Bundles with $c=4$.}
Here $d\le16$. For $s=5$ we have $D=4t-3$, and $t/D$ decreases with $t$. At $t=18$ we have
$D=69$, and
\[
 (U+d)\beta+d\beta'<\frac{486\cdot15}{69^2}
    +16\cdot6\Bigl(\frac{49\cdot18}{40\cdot69}\Bigr)^5<2 .
\]
For $s\ge6$ the bound on $(U+d)\beta$ is largest at $s=6$ and $t=18$, where $D=86$. The
fraction in~\eqref{eq:tail} equals $(s-1)/D<1/p$. Therefore
\[
 (U+d)\beta+d\beta'<\frac{486\cdot21}{86^2}
    +\frac{16}{5!}\Bigl(\frac{13}{10}\Bigr)^5<2 .
\]

\paragraph{Bundles with $c\ge5$.}
Now $s\ge6$ and $(U+d)\beta<\rho\cdot\frac{21}{25}<\frac32$. The fraction
in~\eqref{eq:tail} is at most $(s-1)/D<1/p$. By~\eqref{eq:c} we have $c+1>\sqrt{d/2}$, that is, $d<2(c+1)^2$. Hence
\[
 d\beta'<\frac{2(c+1)^2}{(c+1)!}\Bigl(\frac{13}{10}\Bigr)^{c+1}<\frac12 .
\]
This holds for $c=5$, and the bound decreases with $c$.

In all cases with~\eqref{eq:delete-test}, both expressions in the maximum are at
most $(U+d)\beta+d\beta'<2$.

\paragraph{Extension.}
By~\eqref{eq:admissible} and~\eqref{eq:large-bounds}, $t<\lambda\le\min\{a,\sqrt U\}<\frac{49}{40}t$ and $a\le U/t<3t/2$. Hence
\begin{equation}\label{eq:extension-large}
 \xi<\frac{9t}{40(t-c)},\qquad
 \frac{a-\lambda}{a-1}\le\frac{a-\lambda}{a-2}\le\frac{t/2}{3t/2-2}\le\frac9{25} .
\end{equation}

Let $c\le5$. Since $a\ge t+1$, we have $f(1)\le4(3/4)^t$ and $\lambda f(1)\le\frac{49}{40}\cdot4t(3/4)^t<\frac12$, since the middle term decreases for $t\ge18$. For
$c=5$ we get $\xi<\frac9{20}$ and $E<\frac12+4\cdot\frac9{25}<2$, while $\binom52+3+2=15<d$. For $c=4$ we get $3\xi<0.87$ and $E<\frac12+3\cdot\frac9{25}<2\le d-3$. For $c=3$ we have
$f(1)=2^{2-a}$, so $\lambda f(1)<0.001$ and
$2\xi+E<0.54+0.001+0.36<1$.

Let $c\ge6$. Since $c<t/2$, we have $\xi<\frac9{20}$. Bernoulli's inequality gives
\[
 \Bigl(\frac{c-2}{c-1}\Bigr)^{a-1}=\Bigl(1+\frac1{c-2}\Bigr)^{-(a-1)}
 \le\frac{c-2}{a+c-3}<\frac{c-2}a .
\]
Since $\lambda\le a$, this shows $\lambda f(1)<(c-1)(c-2)$. With~\eqref{eq:extension-large} we get
$E<(c-1)(c-2)+\frac9{25}(c-1)<(c-1)^2$. Therefore
\[
 \binom c2+c-2+E<\frac{c(c-1)}2+(c-1)+(c-1)^2=\frac{3c(c-1)}2<2c^2\le d
\]
by~\eqref{eq:c-large}. This
completes the proof of Lemma~\ref{lem:constants}.\qed

\section{Covers with \texorpdfstring{$t(t+1)$}{t(t+1)} blocks}\label{app:planes}

\begin{proof}[Proof of Proposition~\ref{prop:integer}]
If an affine plane of order $t$ exists and $t\mid n$, take $n/t$ copies of each of its
points. If an almost projective plane of order $t$ exists and $t+1\mid n$, take
$n/(t+1)$ copies. Both give $nt$ points and blocks of size $n$.

Conversely, suppose $t(t+1)$ blocks of size at most $n$ cover all pairs of $nt$ points.
Every point lies in at least $\lceil(nt-1)/(n-1)\rceil\ge t+1$ blocks. Counting
incidences shows that every point lies in exactly $t+1$ blocks and every block has exactly
$n$ points. Merge points that lie in the same blocks and record their multiplicities.
Giving each merged point its multiplicity divided by $n$ as weight, we obtain total weight
$t$ and weight one on every block. By \citet[Lemma~4.9]{hhs}, either the merged points and
the blocks form an almost projective plane of order $t$, or some of the merged points
together with the blocks form an affine plane of order $t$. In the second case there may be
additional merged points.

\emph{Almost projective planes.} Put $w=t(t+1)$ and let $A$ be the $w\times w$
incidence matrix with the points as rows. The $t+1$ blocks through a point contain $t(t+1)$
incidences with the $w-1$ other points. So every point shares two blocks with exactly one other
point and one block with each of the rest. Hence $AA^\top=tI+J+\Pi$, where $J$ is the
all-ones matrix and $\Pi$ is the permutation matrix of a perfect matching. On the constant vector
the eigenvalue is $t+w+1=(t+1)^2$. On its orthogonal complement the eigenvalues
are $t+1$ and $t-1$, with multiplicities $w/2-1$ and $w/2$. In particular $A$ is
invertible. The vector $x$ of multiplicities satisfies $A^\top x=n\mathbf 1$, and the unique solution is
constant with value $n/(t+1)$. Hence $t+1\mid n$.

The eigenvalues also give
\[
        \det(A)^2=(t+1)^2\,(t+1)^{w/2-1}\,(t-1)^{w/2}
                 =(t+1)^{w/2+1}\,(t-1)^{w/2}.
\]
The left side is the square of a positive integer. If $t\equiv0,3\pmod4$, then $w/2=t(t+1)/2$ is even, so $t+1$ must be a square. If
$t\equiv1,2\pmod4$, then $w/2$ is odd, so $t-1$ must be a square. This proves the last statement of the proposition.

\emph{Affine planes.} Let $x_P$ be the multiplicity of the affine point $P$. An additional
merged point corresponds to a set of $t+1$ lines. These lines contain every affine point,
because the additional point shares a block with it. Suppose that $i$ of them belong to one
parallel class, where $2\le i\le t-1$. The other $t+1-i\le t-1$ lines then meet a line of this
class that is not in the set in at most $t-1$ points, a contradiction. So each class
contributes $0$, $1$ or $t$ lines. Suppose every class contributes one line, and fix one of
these lines. The other $t$ lines have $t(t-1)$ incidences outside it, and this is the
number of points there. So any two of them meet on the fixed line, and all $t+1$ lines pass through one
point. But then the additional point lies in the same blocks as this affine point and would have been merged with it.
Hence every additional point corresponds to one full parallel class and one further line.

Let $Y$ be the total multiplicity of the additional points. For a parallel class $i$, let
$y_i$ and $z_i$ be the total multiplicities of those that contain class $i$ in full
and of those whose further line lies in class $i$. The $t$ lines of the class contain $nt$ points in total, and
every affine point lies on one of them. Hence
\begin{equation}\label{eq:classes}
                    ty_i+z_i=Y\qquad\text{for every class }i .
\end{equation}
Suppose $Y>0$. Assign to each additional point the pair of classes that it uses. Any two
additional points share a block, so these pairs intersect. By~\eqref{eq:classes} every class
occurs in some pair. Since there are at least four classes, all pairs contain a
common class $H$. Then $y_H+z_H=Y$, and~\eqref{eq:classes} gives $y_H=0$. For every other
class $i$ we have $z_i=0$ and $y_i>0$. Two additional points with different full classes
share a block only if their further lines in $H$ agree. Hence all additional points have the same further line~$K$.

Choose an affine point $P$ that does not lie on $K$. If $Y=0$, choose any affine point.
The $t+1$ lines through $P$ contain each copy of $P$ exactly $t+1$ times and every other
point once. This gives $(t+1)n=nt+tx_P$, so $n=tx_P$ and $t\mid n$.
\end{proof}

\section{Constant continuations do not suffice on a given instance}\label{sec:six}
\begin{proposition}
There is a binary instance on which, for every first type, an allocation
of its full MMS permits all remaining agents to receive their full MMS
whenever they all have the same type. Yet the optimal guarantee over all
sequences on this instance is $1/2$.
\end{proposition}
\begin{proof}
Consider three agents and six goods numbered $0$ through $5$. Type $A$
approves all six. Each of six other types approves one of the triples
\[
             012,\quad 013,\quad 023,\quad 145,\quad 245,\quad 345,
\]
where $012$ denotes $\{0,1,2\}$, and similarly for the others. Type $A$ has
MMS two and each other type has MMS one. Every possible first agent can
receive their full MMS while leaving each type at least twice its MMS in
approved goods. This is as much as two later agents of the same type could
need. An agent who approves a triple can take any good in it.
An agent of type $A$ can take $04$, since this leaves four goods for $A$
and removes exactly one good from each triple.

Yet no policy guarantees more than half of MMS on this instance. Let $A$
arrive first. To exceed half they must receive at least two goods. If a
triple contains two of them, two agents who approve just that triple can
follow. The only pairs outside all triples are $04$ and $05$, so no bundle
of three or more goods works either.

After $04$, the triples reduce to $12,13,23,15,25,35$, all six pairs of
the four remaining goods. Exchanging $4$ and $5$ gives the same conclusion
after $05$. A second agent of type $A$ must take at least two more goods.
Whichever pair they take, the type left with just that pair can arrive last
and receive value zero.

Conversely, give each of the first two agents one
good they approve and the last agent the rest. Every type starts with at
least three approved goods, so this guarantees half.
\end{proof}

\end{document}